\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The PPT\textasciicircum 2 conjecture through a qutrit: barriers at 1/5 and a smaller constant when the first factor acts on M3},
  pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\M}{\mathrm{M}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\spn}{\operatorname{span}}

\makeatletter
\def\@setabstracta{\ifvoid\abstractbox\else\skip@20\p@\advance\skip@-\lastskip\advance\skip@-\baselineskip\vskip\skip@\unvbox\abstractbox\fi}
\makeatother

\title[The PPT$^2$ conjecture through a qutrit]{The PPT$^2$ conjecture through a qutrit: barriers at $\frac15$ and a smaller constant when the first factor acts on $\M_3$}
\author{Tejasvi Singh Tomar}

\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}
\date{}

\begin{document}
\begin{abstract}
The PPT$^2$ conjecture, that composites of PPT (completely positive and completely copositive) maps are entanglement breaking, is false in general. It holds for composites through a qubit (the qubit theorem of K.~Henry); through a qutrit it holds when both outer dimensions are at most $3$ (Christandl, M\"uller-Hermes and Wolf; Chen, Yang and Tang) and even when only one is (Henry), and it is open otherwise. For PPT maps $\Phi\colon \M_{d_1}\to \M_3$ and $\Psi\colon \M_3\to \M_{d_2}$, averaging the qubit theorem over the qubit compressions of the middle qutrit shows, as in the companion paper for $d_1=d_2$, that $W+\frac15\,\Phi^*(I)^\top\otimes\Psi(I)$ is separable, where $W$ is the Choi matrix of $\Psi\circ\Phi$; the open question is whether $W$ itself is separable. Let $\Lambda(3)$ be the least $c$ for which $\rho+c\,I\otimes I$ is separable for the Choi matrix $\rho$ of every PPT channel $\M_3\to \M_3$. We prove, without the qubit theorem, that $0.118\le\Lambda(3)<\frac15$, where the lower bound comes from an exact certificate whose arithmetic is checked in Lean 4. So applying the qubit theorem to PPT pieces of $J(\Phi)$, the Choi matrix of $\Phi$, supported on planes of the middle space replaces $\frac15$ by $\Lambda(3)$ for all pairs with $d_1=3$, but by no smaller constant; a different argument of Henry shows that $W$ itself is then separable. Certificates built from the qubit theorem independently of $\Phi$ and $\Psi$ cannot lower $\frac15$. For $d_1,d_2\ge4$, neither can averages of certificates that act separately on the input, middle and output spaces, even with PPT$^2$ through a qutrit in all smaller outer dimensions.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introB}

A linear map $\Theta\colon\M_m\to\M_n$ is \emph{PPT} if both $\Theta$ and $\vartheta\circ\Theta$ are completely positive, where $\vartheta$ is the transpose. It is \emph{entanglement breaking} (EB) if its Choi matrix $J(\Theta)=\sum_{a,b}E_{ab}\otimes\Theta(E_{ab})$ is separable. The PPT$^2$ conjecture asserts that the composite of two PPT maps is EB. It was proposed by Christandl in 2012, with a view to repeater scenarios, where a map acts more than once \cite{CMHW}. In general it is false: there are PPT maps $\M_{10}\to\M_6\to\M_{10}$ whose composite is not EB \cite{OAI,DBH}, although the composite of two PPT channels never has a positive secret-key capacity \cite{DBH}. The question is then for which dimensions, or classes of maps, it holds. In equivalent forms, it says that two parties who each apply a PPT map to their half of a shared state always end with a separable state, and that a positive map applied after a PPT map gives a decomposable map \cite{CMHW}.

The middle dimension limits how entangled a composite can be: the Choi matrix of a composite through $\M_k$ has Schmidt number at most $k$ \cite{TH}. The conjecture holds for composites through a qubit, $\M_m\to\M_2\to\M_n$, with arbitrary outer dimensions \cite{Henry} (the qubit theorem), and for composites with an outer qubit and arbitrary middle dimension \cite{LQ}; in this paper, results whose proofs use the qubit theorem, directly or through another result, are labelled `given \cite{Henry}'. Composites through a qutrit are therefore the next case. For them the conjecture holds when both outer dimensions are at most $3$ \cite{CMHW,CYT}, and even when only one of them is \cite[Corollary~2(2)]{HenryH}; when both are at least $4$ it is open. Beyond these dimensions it has been proved for further classes of maps, such as Gaussian channels and maps with certain unitary symmetries, and asymptotic versions are known, for instance for iterates of unital or trace-preserving PPT maps (see \cite{CMHW} and the references there).

This paper concerns composites $\Psi\circ\Phi$ of PPT maps through a qutrit, $\Phi\colon\M_{d_1}\to\M_3$ and $\Psi\colon\M_3\to\M_{d_2}$, with $W:=J(\Psi\circ\Phi)$ and $M:=\Phi^*(I)^\top\otimes\Psi(I)$, the Choi matrix of $\Psi\circ\tau\circ\Phi$ with $\tau(X)=\Tr(X)\,I_3$. Applying \cite{Henry} to the compressions of the middle qutrit to a qubit and averaging shows that $W+\frac15M$ is separable (Proposition~\ref{prop:HA}; for $d_1=d_2$ this is \cite[Proposition~7.21]{A}), while PPT$^2$ through a qutrit, for the given outer dimensions, says that $W$ itself is separable. We ask how far the constant $\frac15$ can be lowered, for arbitrary outer dimensions. Since PPT$^2$ through a qutrit is the statement with the constant $0$, every constant below $\frac15$ that holds for all pairs in a class narrows, for that class, the gap between what the qubit theorem gives and what the conjecture asserts. The companion paper \cite{A} studies, for $d_1=d_2$, the twirl of $W$ over local diagonal unitaries.

\subsection*{Main results} Three statements summarize the paper. The first shows that the averaging argument behind $\frac15$ cannot be improved without using the pair.

\begin{theoremA}[Theorem~\ref{thm:F1}, Corollary~\ref{cor:F1} and Theorem~\ref{thm:B2}]
For $\lambda<\frac15$, no certificate that is independent of the pair and applies the qubit theorem \cite{Henry} after fixed completely positive maps, transposes, conjugations $\Ad_G\circ\,\cdot\,\circ\Ad_{G^{-1}}$ with invertible $G$, or averages of these shows that $W+\lambda M$ is separable for all PPT pairs. For outer dimensions $d_1,d_2\ge3$ with $\max(d_1,d_2)\ge4$, the bound $\frac15$ persists for averages of certificates that apply fixed maps separately to the input, middle and output spaces, even when PPT$^2$ for maps on $\M_3$, the separability of PPT states on $\C^2\otimes\C^3$ and PPT$^2$ through a qutrit in all smaller outer dimensions are added.
\end{theoremA}

So induction on the outer dimension by averaging cannot work. For a first factor on $\M_3$, however, a smaller constant suffices.

\begin{theoremB}[Theorems~\ref{thm:D3} and~\ref{thm:L3}, Remark~\ref{rem:rigid}]
Let $\Lambda(3)$ be the least $c$ such that $\rho+c\,I\otimes I$ is separable for the Choi matrix $\rho$ of every PPT channel $\M_3\to\M_3$. Then $0.118\le\Lambda(3)<\frac15$.
\end{theoremB}

\begin{theoremC}[given \cite{Henry}; Corollary~\ref{cor:D3}]
For all PPT maps $\Phi\colon\M_3\to\M_3$ and $\Psi\colon\M_3\to\M_{d_2}$, the operator $W+\Lambda(3)M$ is separable.
\end{theoremC}

Theorem~B does not use \cite{Henry}. Theorem~C is what certificates adapted to one factor (defined below) give, and by Theorem~B they cannot give a constant below $0.118$ for all pairs. For the pairs of Theorem~C more is true: $W$ itself is separable \cite[Corollary~2(2)]{HenryH}. The proof there is not of this kind. It starts from a separable decomposition of $J(\Phi)$ compressed to $\C^3\otimes V$, for one plane $V\subset\C^3$, and extends it by Schur complements to a decomposition of $J(\Phi)$ into a product operator and terms supported on planes of the middle space. These terms need not be PPT, so the qubit theorem does not apply to them, but the PPT property of $\Psi$ makes the image of each one separable. The argument needs the compression to be separable. This is automatic when $d_1\le3$, but not when $d_1\ge4$, since $\C^4\otimes\C^2$ has PPT entangled states; the same holds for $\Psi^*$ and $d_2$. For $d_1,d_2\ge4$ we know of no constant below $\frac15$ that holds for all pairs.

\subsection*{The route} A certificate below $\frac15$ that applies the qubit theorem after operations of the kind in Theorem~A must therefore depend on the pair; the certificates behind Theorems~B and~C depend on one factor. Certificates adapted to one factor $\Phi$ express $\rho+\lambda\,\rho_A\otimes I$, where $\rho=J(\Phi)$ and $\rho_A=\Phi^*(I)^\top$, as a separable operator plus a sum of PPT operators supported on $\C^{d_1}\otimes V$ with planes $V\subseteq\C^3$; then $W+\lambda M$ is separable for every partner $\Psi$ (Lemma~\ref{lem:QDbasic}). The least such $\lambda$ is the one-sided constant $\lambda_{\mathrm{QD}}(\Phi)\le\frac15$, and the difficulty is uniformity. For fixed $d$, the largest one-sided constant $\Lambda(d)$ over all nonzero PPT maps $\Phi\colon\M_d\to\M_3$ is attained at an extreme PPT channel $\M_n\to\M_3$ with $n\le d$. Call a PPT channel \emph{rigid} if its one-sided constant is $\frac15$. Then $\Lambda(d)<\frac15$ unless some extreme PPT channel $\M_n\to\M_3$ with $n\le d$ is rigid, and $W+\Lambda(d)M$ is separable for every pair with $d_1=d$ (Lemma~\ref{lem:U}(d), (e)).

At $d=3$ no PPT channel is rigid (Theorem~\ref{thm:D3}), so by compactness $\Lambda(3)<\frac15$ (Lemma~\ref{lem:U}(b), (d)); the proof uses that the kernels of the Choi matrix of a rigid channel and of its partial transpose meet every $\C^3\otimes V$ (Theorem~\ref{thm:G3}). Since PPT operators on $\C^3\otimes\C^2$ are separable, this $\Lambda(3)$ is the constant of Theorem~B. This proves the upper bound of Theorem~B, and Theorem~C follows. The lower bound comes from an explicit strictly PPT map and an exact rational entanglement witness, certified by the dual form of the PPT symmetric extension test of level~$2$ \cite{DPS} (Theorem~\ref{thm:L3}). It also bounds what certificates adapted to one factor can give at $d_1=3$, even though PPT$^2$ is known there for every $d_2$. Numerical searches in Section~\ref{ssec:d3} suggest that $\Lambda(3)$ is about $0.1188$, close to the lower bound.

\subsection*{Computations} Computational facts are marked $\dagger$ and listed in Table~\ref{tab:verify4}. The exact facts, $\dagger$1--$\dagger$3, $\dagger$8, $\dagger$10 and $\dagger$11, use rational or Gaussian-rational arithmetic. They are used in the proofs that cite them and are also proved in Lean~4 on the deposited data (Appendix~\ref{app:lean}). Neither the deductions in the text that derive results from them, such as Lemma~\ref{lem:DL}, nor the cited results, such as \cite{Henry} and the separability of PPT operators on $\C^3\otimes\C^2$, are formalized. The numerical facts, $\dagger$4--$\dagger$7, $\dagger$9, $\dagger$12 and $\dagger$13, use floating point and are not used in any proof. Scripts, data and the Lean code are in the software deposit \cite{deposit}.

\subsection*{Organization} Section~\ref{sec:prelimB} fixes notation and restates the bound $\frac15$, Sections~\ref{ssec:barrier}--\ref{ssec:onesided} and~\ref{ssec:d3} contain the results described above, and Section~\ref{sec:openB} poses open problems, among them whether $\Lambda(d)<\frac15$ for $d\ge4$, which Corollary~\ref{cor:G3core} reduces to a class of extreme PPT channels. Sections~\ref{ssec:certs} and~\ref{ssec:beyondnum} are not used in Section~\ref{ssec:d3}: Section~\ref{ssec:certs} gives exact certificates at explicit strictly PPT factors near points computed in floating point, for instance $W-\frac1{20}M$ separable for a pair at $d=4$ (Theorem~\ref{thm:CERT}) and $W+\frac1{10}M$ separable for every partner of a factor near a residual point (Section~\ref{ssec:notationB}, Theorem~\ref{thm:CERT1S}), and Section~\ref{ssec:beyondnum} reports numerical values of pair-adapted and one-sided constants. Appendix~\ref{app:certs} describes the exact certificates, Appendix~\ref{app:lean} their Lean checks, and Appendix~\ref{app:proofD3} proves Theorem~\ref{thm:D3}; the supplement [Supp] lists the deposited computations (S1).

\section{Preliminaries}\label{sec:prelimB}

\subsection{Notation}\label{ssec:notationB}
We write $\M_n$ for the complex $n\times n$ matrices, $E_{ab}$ for the matrix units, $\Theta^*$ for the adjoint of a linear map $\Theta$ with respect to the trace inner product, $\vartheta$ for the transpose, and $\Ad_X(Y):=XYX^*$. An operator on $\C^m\otimes\C^n$ is separable if it is a positive combination of products $P\otimes Q$ of positive semidefinite operators. For PPT maps $\Phi\colon\M_{d_1}\to\M_3$ and $\Psi\colon\M_3\to\M_{d_2}$ put $\rho:=J(\Phi)$ on $\C^{d_1}\otimes\C^3$ and $\sigma:=J(\Psi^*)$ on $\C^{d_2}\otimes\C^3$, with the outer factor first, and $\rho_A:=\Tr_2\rho=\Phi^*(I_3)^\top$. The residual points of \cite[$\dagger$1]{A} are $20$ pairs of maps $\M_4\to\M_3\to\M_4$ that the random semidefinite searches of \cite[Section~9]{A} found in a configuration that the theorems of \cite{A} leave open. They are PPT to within $10^{-7}$ and known only in floating point, and they are not known to be extreme.

\subsection{The constant \texorpdfstring{$\lambda(\Phi,\Psi)$}{lambda(Phi,Psi)}}\label{sec:beyond}

Throughout this paper $\Phi\colon\M_{d_1}\to\M_3$ and $\Psi\colon\M_3\to\M_{d_2}$ are nonzero PPT maps with arbitrary $d_1,d_2\ge1$; in \cite{A}, $d_1=d_2=d$. We write $\tau(X):=\Tr(X)\,I_3$ for $X\in\M_3$, $\Omega:=\sum_ie_i\otimes e_i$ (not normalized), and ${}^\Gamma$ for the partial transpose on the first tensor factor. Put
\[
W:=J(\Psi\circ\Phi),\qquad M:=J(\Psi\circ\tau\circ\Phi)=\Phi^*(I_3)^\top\otimes\Psi(I_3),
\]
and, for linear $S\colon\M_3\to\M_3$, $L_{\Phi,\Psi}(S):=J(\Psi\circ S\circ\Phi)$, so that $W=L_{\Phi,\Psi}(\mathrm{id})$ and $M=L_{\Phi,\Psi}(\tau)$. Since $M$ is a product of positive semidefinite operators, the $\lambda\in\mathbb R$ for which $W+\lambda M$ is separable form a closed half-line; let $\lambda(\Phi,\Psi)$ be its left end. Proposition~\ref{prop:HA} gives $\lambda(\Phi,\Psi)\le\frac15$, and PPT$^2$ through a qutrit is the statement that $\lambda(\Phi,\Psi)\le0$ for all pairs. Let $\lambda^*(d)$ be the supremum of $\lambda(\Phi,\Psi)$ over all pairs with $d_1=d$ and arbitrary $d_2$.

\subsection{The constant \texorpdfstring{$\frac15$}{1/5}}\label{ssec:fifth}
For $d_1=d_2$ the following proposition is \cite[Proposition~7.21]{A}; its proof applies verbatim to arbitrary $d_1,d_2$, and we restate it in that form.

\begin{proposition}[given \cite{Henry}]\label{prop:HA}
Let $d_1,d_2\ge1$ and let $\Phi\colon\M_{d_1}\to\M_3$ and $\Psi\colon\M_3\to\M_{d_2}$ be PPT. Then
\[
5\,J(\Psi\circ\Phi)+\Phi^*(I_3)^\top\otimes\Psi(I_3)
\]
is separable.
\end{proposition}

\begin{proof}
For a rank-$2$ projection $P=VV^*$ on $\C^3$ ($V\colon\C^2\to\C^3$ an isometry), $\Psi\circ\Ad_P\circ\Phi=(\Psi\circ\Ad_V)\circ(\Ad_{V^*}\circ\Phi)$ is a composite of PPT maps through $\M_2$: $\Ad_{V^*}\circ\Phi$ is PPT, and $\Psi\circ\Ad_V$ is completely positive with $\vartheta\circ\Psi\circ\Ad_V=(\vartheta\circ\Psi)\circ\Ad_V$ completely positive. By \cite{Henry} it is EB. For $P$ Haar distributed, $\mathbb E[P\otimes P]=\frac5{12}I+\frac1{12}F$, $F$ the swap (take traces against $I$ and $F$: $9a+3b=(\Tr P)^2=4$ and $3a+9b=\Tr P^2=2$), so $\mathbb E[\Tr(PXPY)]=\frac5{12}\Tr(XY)+\frac1{12}\Tr X\Tr Y$ and $\mathbb E[\Ad_P]=\frac5{12}\mathrm{id}+\frac1{12}\Tr(\cdot)I_3$. Hence $\frac5{12}J(\Psi\circ\Phi)+\frac1{12}J\bigl(\Tr(\Phi(\cdot))\Psi(I_3)\bigr)$ is an average of separable operators, and $J(\Tr(\Phi(\cdot))\Psi(I_3))=\Phi^*(I_3)^\top\otimes\Psi(I_3)$.
\end{proof}

\section{Pair-independent certificates}\label{ssec:barrier}
This section proves Theorem~A of the introduction: it treats certificates that apply the qubit theorem \cite{Henry} after pair-independent operations (Theorem~\ref{thm:F1}) and averages of slot-wise certificates (Theorem~\ref{thm:B2}).

Let $\mathcal K$ be the closed convex cone of linear maps on $\M_3$ generated by the maps $\Ad_K$ and $\vartheta\circ\Ad_K$ with $K\in\M_3$ and $\rank K\le2$.

\begin{lemma}[given \cite{Henry}]\label{lem:Kcert}
For every $S\in\mathcal K$ and every PPT pair $(\Phi,\Psi)$ as above, $\Psi\circ S\circ\Phi$ is EB.
\end{lemma}

\begin{proof}
Let $\rank K\le2$. Choose isometries $\iota_1,\iota_2\colon\C^2\to\C^3$ with $\operatorname{ran}K\subseteq\operatorname{ran}\iota_1$ and $(\ker K)^\perp\subseteq\operatorname{ran}\iota_2$. Then $K=\iota_1K_0\iota_2^*$ with $K_0:=\iota_1^*K\iota_2\in\M_2$, and $\Psi\circ\Ad_K\circ\Phi=(\Psi\circ\Ad_{\iota_1K_0})\circ(\Ad_{\iota_2^*}\circ\Phi)$. A completely positive map after a PPT map, and a PPT map after a completely positive map, are PPT, so this is a composite of PPT maps through $\M_2$, which is EB by \cite{Henry}. For $\vartheta\circ\Ad_K$, the map $\Psi\circ\vartheta$ is PPT ($J(\Psi\circ\vartheta)=J(\Psi)^\Gamma$), and the first case applies to the pair $(\Phi,\Psi\circ\vartheta)$. Finally, EB maps form a closed convex cone.
\end{proof}

\begin{remark}\label{rem:Kclosed}
The cone $\mathcal K$ is closed under the operations that do not depend on the pair: $C_1\circ\mathcal K\circ C_2\subseteq\mathcal K$ for completely positive maps $C_1,C_2$ on $\M_3$ (since $\Ad_A\circ\Ad_K\circ\Ad_B=\Ad_{AKB}$), $\vartheta\circ\mathcal K=\mathcal K\circ\vartheta=\mathcal K$ (since $\vartheta\circ\Ad_K=\Ad_{\bar K}\circ\vartheta$), and $\Ad_G\circ\mathcal K\circ\Ad_{G^{-1}}=\mathcal K$ for invertible $G$. Every EB map on $\M_3$ lies in $\mathcal K$, and so do the averages of Proposition~\ref{prop:HA} and every average of compressions to qubits in any frame. Moreover, by duality with the PPT cone, a linear map $A\colon\M_3\to\M_2$ makes $A\circ\Phi$ PPT for every PPT $\Phi$ exactly when $A$ is decomposable, and likewise for $B\colon\M_2\to\M_3$ and $\Psi\circ B$. Every composite $B\circ A$ of decomposable maps through $\M_2$ is a finite sum of generators of $\mathcal K$, and every generator is such a composite. So $\mathcal K$ is the closed cone of middle maps that the qubit theorem \cite{Henry} certifies uniformly over all PPT pairs.
\end{remark}

\begin{theorem}\label{thm:F1}
For $\lambda\in\mathbb R$, $\mathrm{id}+\lambda\tau\in\mathcal K$ if and only if $\lambda\ge\frac15$. Equivalently, $|\Omega\rangle\langle\Omega|+\lambda\,I\otimes I$ lies in $\mathrm{SN}_2+\mathrm{SN}_2^\Gamma$, where $\mathrm{SN}_2$ is the cone of positive semidefinite operators on $\C^3\otimes\C^3$ of Schmidt number at most $2$, if and only if $\lambda\ge\frac15$.
\end{theorem}

\begin{proof}
Let $u_1,\dots,u_{12}$ be the vectors of four mutually unbiased bases of $\C^3$ and $\Pi_k:=I-u_ku_k^*$. These vectors form a complex projective $2$-design \cite{KR}, $\sum_k(u_ku_k^*)^{\otimes2}=I+F$ with $F$ the swap, and a direct computation gives
\begin{equation}\label{eq:MUB}
\sum_{k=1}^{12}\Ad_{\Pi_k}=5\,\mathrm{id}+\tau,\qquad\sum_{k=1}^{12}\Pi_k=8\,I.
\end{equation}
Hence $\mathrm{id}+\frac15\tau=\frac15\sum_k\Ad_{\Pi_k}\in\mathcal K$, and since $\tau=\sum_{i,j}\Ad_{E_{ij}}\in\mathcal K$, also $\mathrm{id}+\lambda\tau\in\mathcal K$ for $\lambda\ge\frac15$.

Conversely, let $Z:=2\,I\otimes I-|\Omega\rangle\langle\Omega|$. For $\rank K\le2$ we have $J(\Ad_K)=|k\rangle\langle k|$ with $k=(I\otimes K)\Omega$, $\langle k|k\rangle=\|K\|_2^2$ and $\langle\Omega|k\rangle=\Tr K$, so $\Tr(Z\,J(\Ad_K))=2\|K\|_2^2-|\Tr K|^2\ge0$, because $|\Tr K|\le\|K\|_1\le\sqrt2\,\|K\|_2$ when $K$ has at most two nonzero singular values. For every $K$, $J(\vartheta\circ\Ad_K)$ is the partial transpose of $|k\rangle\langle k|$ on the second factor, and the partial transpose of $Z$ on that factor is $2I-F\succeq0$; so $\Tr(Z\,J(\vartheta\circ\Ad_K))\ge0$. Hence $\Tr(Z\,J(S))\ge0$ for all $S\in\mathcal K$. Since $\Tr(Z\,J(\mathrm{id}))=6-9=-3$ and $\Tr(Z\,J(\tau))=18-3=15$, the inclusion $\mathrm{id}+\lambda\tau\in\mathcal K$ forces $\lambda\ge\frac15$. The second form is the first under $S\mapsto J(S)$: the operators $J(\Ad_K)$ with $\rank K\le2$ are the rank-one elements of $\mathrm{SN}_2$, and the partial transposes on the two factors give the same cone $\mathrm{SN}_2^\Gamma$, because $\mathrm{SN}_2$ is invariant under the full transpose.
\end{proof}

On the maps $\Ad_K$ alone, Theorem~\ref{thm:F1} is the Schmidt-number bound for isotropic states used in the remark after \cite[Proposition~7.21]{A} \cite{TH}; the transposed maps do not help either, because the partial transpose of $Z$ is positive semidefinite.

\begin{corollary}\label{cor:F1}
\begin{enumerate}
\item For $\lambda<\frac15$, no certificate that is independent of the pair and applies the qubit theorem \cite{Henry} after the operations of Remark~\ref{rem:Kclosed} shows that $W+\lambda M$ is separable for all PPT pairs.
\item Suppose that $L_{\Phi,\Psi}$ is injective. This holds if and only if the $\Phi(E_{ij})$ span $\M_3$ and $\Psi$ is injective on $\M_3$, which needs $d_1,d_2\ge3$ and holds for generic pairs with $d_1,d_2\ge3$. Then for $\lambda<\frac15$ there are no $S_1,\dots,S_m\in\mathcal K$, chosen in any way depending on $(\Phi,\Psi)$, with $W+\lambda M=\sum_kL_{\Phi,\Psi}(S_k)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) follows from Theorem~\ref{thm:F1}, Lemma~\ref{lem:Kcert} and Remark~\ref{rem:Kclosed}. (b) If $W+\lambda M=\sum_kL_{\Phi,\Psi}(S_k)$, then $L_{\Phi,\Psi}(\sum_kS_k-\mathrm{id}-\lambda\tau)=0$, so $\mathrm{id}+\lambda\tau=\sum_kS_k\in\mathcal K$ and $\lambda\ge\frac15$. For the criterion, $L_{\Phi,\Psi}(S)=(\Phi^\natural\otimes\Psi)(J(S))$ with $\Phi^\natural(Y):=\Phi^*(Y^\top)^\top$, and $S\mapsto J(S)$ is a linear bijection.
\end{proof}

Corollary~\ref{cor:F1}(b) concerns maps in $\mathcal K$. Pair-adapted factorizations $S=B\circ A$ with $A\colon\M_3\to\M_2$ and $B\colon\M_2\to\M_3$ such that $A\circ\Phi$ and $\Psi\circ B$ are PPT for the given pair are certified by \cite{Henry} as well, and they are used in Sections~\ref{ssec:certs} and~\ref{ssec:beyondnum}; their factors $A$, $B$ need not be decomposable, or even positive.

A pair-independent argument may also apply maps on the outer spaces. Call a triple $(a,b,c)$ of linear maps on $\M_{d_1}$, $\M_3$ and $\M_{d_2}$ \emph{certified} if $c\circ\Psi\circ b\circ\Phi\circ a$ is EB for all PPT pairs. Since $(a,b,c)\mapsto J(c\circ\Psi\circ b\circ\Phi\circ a)$ is trilinear, a representation
\begin{equation}\label{eq:trilinear}
\mathrm{id}\otimes\mathrm{id}\otimes\mathrm{id}+\lambda\,\mathrm{id}\otimes\tau\otimes\mathrm{id}=\lim\textstyle\sum_kt_k\,a_k\otimes b_k\otimes c_k
\end{equation}
with $t_k\ge0$ and certified triples $(a_k,b_k,c_k)$ shows that $W+\lambda M$ is separable for all pairs. Every average of slot maps (compressions, frames, gauges, transposes, positive pre- and post-processing) is of this form. On $\M_n$ let $\mathrm{POS}_n$ and $\mathrm{DEC}_n$ be the cones of positive and of decomposable maps, and for $r\le n$ let $Q_r^{\mathrm{in}}(n)$ and $Q_r^{\mathrm{out}}(n)$ be the cones generated by $\Ad_A\circ p$ and by $p\circ\Ad_A$, respectively, with $\rank A\le r$ and $p\in\mathrm{POS}_n$. The known theorems certify the following product cones of triples:
\begin{itemize}
\item $\mathcal C_1=Q_3^{\mathrm{in}}(d_1)\otimes\mathrm{DEC}_3\otimes Q_3^{\mathrm{out}}(d_2)$, by PPT$^2$ for maps on $\M_3$ \cite{CMHW,CYT};
\item $\mathcal C_2=\mathrm{POS}_{d_1}\otimes\mathcal K\otimes\mathrm{POS}_{d_2}$, by Lemma~\ref{lem:Kcert} and because EB maps stay EB after positive maps;
\item $\mathcal C_3=Q_2^{\mathrm{in}}(d_1)\otimes\mathrm{DEC}_3\otimes\mathrm{POS}_{d_2}$ and its mirror $\mathcal C_3'$, because PPT operators on $\C^2\otimes\C^3$ are separable \cite{Peres,HHH,Woronowicz}.
\end{itemize}
If PPT$^2$ through a qutrit were known in all smaller outer dimensions, the cones $P_{r,r'}=Q_r^{\mathrm{in}}(d_1)\otimes\mathrm{DEC}_3\otimes Q_{r'}^{\mathrm{out}}(d_2)$ with $r\le d_1$, $r'\le d_2$ and $(r,r')\neq(d_1,d_2)$ would be certified as well. By \cite[Corollary~2(2)]{HenryH} this is now known for the cones $P_{r,r'}$ with $\min(r,r')\le3$; for $d_1=d_2=4$ these are all of them.

\begin{theorem}\label{thm:B2}
\begin{enumerate}
\item Let $d_1,d_2\ge3$ with $\max(d_1,d_2)\ge4$. If $\mathrm{id}\otimes\mathrm{id}\otimes\mathrm{id}+\lambda\,\mathrm{id}\otimes\tau\otimes\mathrm{id}$ lies in the closed convex cone generated by $\mathcal C_1$, $\mathcal C_2$, $\mathcal C_3$ and $\mathcal C_3'$, then $\lambda\ge\frac15$.
\item The same holds with all cones $P_{r,r'}$ added, for the same $d_1,d_2$.
\end{enumerate}
In both cases $\lambda=\frac15$ is attained, by $\mathcal C_2$ and the compressions of Theorem~\ref{thm:F1}.
\end{theorem}

\begin{proof}
For a linear map $a$ on $\M_n$ let $P_n(a):=\int\Ad_U\circ a\circ\Ad_{U^*}\,dU$ over the Haar measure of $U(n)$. It commutes with every $\Ad_U$, so by Schur's lemma ($\M_n=\C I\oplus\mathfrak{sl}_n$) $P_n(a)=\alpha\,\mathrm{id}+\beta\,\tau_n$ with $\tau_n(X)=\Tr(X)I_n$; write $v(a)=(\alpha,\beta)$. The twirl preserves $\Tr_{\mathrm{super}}$, the trace of a map as an operator on $\M_n$, and $\Tr(a(I))$. Since $\Tr_{\mathrm{super}}(\alpha\,\mathrm{id}+\beta\tau_n)=\alpha n^2+\beta n$ and $\Tr\bigl((\alpha\,\mathrm{id}+\beta\tau_n)(I)\bigr)=\alpha n+\beta n^2$, the inequality $\beta\ge\mu_r(n)\,\alpha$ with $\mu_r(n):=\frac{n-r}{rn-1}$ is equivalent to $\Tr_{\mathrm{super}}(a)\le r\,\Tr(a(I))$.

For a positive map $q$ on $\M_r$, $\Tr_{\mathrm{super}}(q)\le r\,\Tr(q(I))$: the difference is $\Tr[J(q)(rI-|\Omega_r\rangle\langle\Omega_r|)]$, $J(q)$ is block-positive, and $rI-|\Omega_r\rangle\langle\Omega_r|$ is separable (an isotropic state with singlet fidelity $0$). For $a=\Ad_A\circ p$ with $p$ positive and $A=\sum_{k\le r}s_k|u_k\rangle\langle w_k|$ (orthonormal $u_k$ and $w_k$), put $U=[u_1,\dots,u_r]$, $V=[w_1,\dots,w_r]$, $S=\operatorname{diag}(s)$ and $q(X):=V^*p(UXU^*)V$, a positive map on $\M_r$. By cyclicity $\Tr_{\mathrm{super}}(a)=\Tr_{\mathrm{super}}(\Ad_S\circ q)$, and $\Tr(a(I))=\sum_ks_k^2\langle w_k|p(I)|w_k\rangle\ge\Tr\bigl((\Ad_S\circ q)(I)\bigr)$ because $UU^*\le I$; so $\Tr_{\mathrm{super}}(a)\le r\,\Tr(a(I))$, and the same holds for $a=p\circ\Ad_A$. Hence $v(a)$ lies in the cone spanned by $(1,0)$ and $(-1,1)$ for $a\in\mathrm{POS}_n\cup\mathrm{DEC}_n$ (positivity of $\alpha\,\mathrm{id}+\beta\tau_n$ means $\beta\ge0$ and $\alpha+\beta\ge0$), in the cone spanned by $(1,\mu_r(n))$ and $(-1,1)$ for $a\in Q_r^{\mathrm{in}}(n)\cup Q_r^{\mathrm{out}}(n)$, and in the cone spanned by $(1,\frac15)$ and $(-1,1)$ for $a\in\mathcal K$ (Theorem~\ref{thm:F1}).

On $\spn\{\mathrm{id},\tau\}^{\otimes3}$, with $s(x):=x_0+x_1$, let
\[
F_a(v\otimes w\otimes u):=(w_0+w_1)\bigl[a\,s(v)s(u)+(a+\tfrac15)(v_1u_1-v_0u_0)\bigr]+\tfrac65\,w_1\,s(v)s(u).
\]
Then $F_a(\mathrm{id}\otimes\mathrm{id}\otimes\mathrm{id})=-\frac15$ and $F_a(\mathrm{id}\otimes\tau\otimes\mathrm{id})=1$. On products of the rays above: if an outer ray is $(-1,1)$, then $F_a=(w_0+w_1)(a+\frac15)\,s(\cdot)\ge0$, since $w_0+w_1\ge0$ on every middle ray and $s\ge0$ on every outer ray. For outer rays $(1,\mu)$ and $(1,\mu')$ with $\mu,\mu'\ge0$: the middle ray $(1,\frac15)$ gives $F_a=\frac65(a+\frac15)(\mu+\mu'+2\mu\mu')\ge0$; the middle ray $(-1,1)$ gives $\frac65(1+\mu)(1+\mu')\ge0$; and the middle ray $(1,0)$, which occurs only with $\mathrm{DEC}_3$, gives $a(\mu+\mu'+2\mu\mu')-\frac15(1-\mu\mu')$. Every generating cone with middle slot $\mathrm{DEC}_3$ has a proper compression in some outer slot, so $\mu+\mu'>0$ there ($\mu_3(n)>0$ for $n\ge4$ and $\mu_r(n)>0$ for $r<n$), and only finitely many values occur. If $a$ is larger than the finitely many bounds $\frac{1-\mu\mu'}{5(\mu+\mu'+2\mu\mu')}$, then the functional $F_a\circ(P_{d_1}\otimes P_3\otimes P_{d_2})$ is nonnegative on all generators, hence on the closed cone, and takes the value $\lambda-\frac15$ on the left side of \eqref{eq:trilinear}.
\end{proof}

So, within positive sums of certified products, induction on the outer dimension by averaging is impossible: even with the cones of Theorem~\ref{thm:B2}(b), averaging reaches $\frac15$ but gives no constant below it. A proof of $\lambda^*(d)<\frac15$ must use at least one of the following: the structure of the given pair; a certificate that is not a positive sum of slot-wise products; or a certified type, not listed above and without outer compression, whose middle cone contains $\mathrm{id}+\gamma\tau$ for some $\gamma<\frac15$.

The qubit-middle argument of \cite{Henry} brings a factor to a $2\times2$ block form with equal diagonal blocks, and a positive semidefinite block matrix $\left(\begin{smallmatrix}I&K\\K^*&I\end{smallmatrix}\right)$ is separable, since the contraction $K$ is a mean of two unitaries, which are normal. With three blocks this fails, even under PPT.

\begin{proposition}\label{prop:K1}
There is a real positive definite operator $X$ on $\C^3\otimes\C^3$ (here the middle factor comes first), written as a $3\times3$ block matrix over the middle factor, with $\Tr X=1$, diagonal blocks $X_{aa}=\frac19I_3$ and $X^\Gamma\succ0$, that is entangled. For every $d\ge3$, embedding the second factor isometrically into $\C^d$ and adding $\frac19I_3\otimes P$, with $P$ the projection onto the complement, gives, after normalization, entangled positive definite PPT operators on $\C^3\otimes\C^d$ whose three diagonal blocks are equal multiples of $I_d$.
\end{proposition}

\begin{proof}
The rational matrix $X$ and a rational matrix $O$ with $I-O^\top O\succ0$ are listed in [Supp, S1]. Entanglement follows from the realignment criterion \cite{CW}: for separable $\sigma$ of trace one the realignment $R(\sigma)$ has trace norm at most $1$, so $\Tr(O^\top R(\sigma))<1$, while $\Tr(O^\top R(X))=\frac{3109624483}{3000000000}$. All properties of $X$ and $O$ are checked in exact arithmetic ($\dagger$3). The embedded operator is PPT as a direct sum of PPT pieces, and it is entangled because its compression to the original factor is a multiple of $X$.
\end{proof}

\section{Classes reduced to known results}\label{ssec:classes}
This section collects classes of factors for which \cite{Henry} or PPT$^2$ for maps on $\M_3$ already makes the composite EB; Theorem~\ref{thm:C1}(a) underlies the certificates adapted to one factor of the route in Section~\ref{sec:introB}.

As before, $\rho:=J(\Phi)$ on $\C^{d_1}\otimes\C^3$ and $\sigma:=J(\Psi^*)$ on $\C^{d_2}\otimes\C^3$, with the outer factor first. For $n\ge1$ let $\mathrm{QD}_n$ (respectively $\mathrm{OR}3_n$) be the closed convex cone generated by the PPT operators on $\C^n\otimes\C^3$ whose middle support, the range of the partial trace over the outer factor, has dimension at most $2$ (respectively, whose outer support, the range of the partial trace over $\C^3$, has dimension at most $3$), and let $\mathrm{SEP}_n$ be the cone of separable operators. The middle and outer ranks of an operator are the dimensions of its middle and outer supports.

\begin{theorem}[given \cite{Henry}]\label{thm:C1}
\begin{enumerate}
\item If $\rho\in\mathrm{QD}_{d_1}+\mathrm{SEP}_{d_1}$ or $\sigma\in\mathrm{QD}_{d_2}+\mathrm{SEP}_{d_2}$, then $\Psi\circ\Phi$ is EB.
\item If $\rho\in\mathrm{QD}_{d_1}+\mathrm{OR}3_{d_1}+\mathrm{SEP}_{d_1}$ and $\sigma\in\mathrm{QD}_{d_2}+\mathrm{OR}3_{d_2}+\mathrm{SEP}_{d_2}$, then $\Psi\circ\Phi$ is EB.
\end{enumerate}
\end{theorem}

\begin{proof}
The map $(\rho,\sigma)\mapsto J(\Psi\circ\Phi)$ is bilinear and continuous, every PPT summand of $\rho$ is $J(\Phi_k)$ for a PPT map $\Phi_k$, and every PPT summand of $\sigma$ is $J(\Psi_l^*)$ for a PPT map $\Psi_l$. Since EB maps form a closed convex cone, it suffices to show that $\Psi_l\circ\Phi_k$ is EB for every pair of generators that occurs. If the middle support of $J(\Phi_k)$, the range of $\Phi_k(I)$, lies in a plane with projection $\Pi$, then $0\preceq\Phi_k(X)\preceq c\,\Phi_k(I)$ for $0\preceq X\preceq cI$ gives $\Phi_k=\Ad_\Pi\circ\Phi_k$, and $\Psi_l\circ\Phi_k=\Psi_l\circ\Ad_\Pi\circ\Phi_k$ is EB by Lemma~\ref{lem:Kcert}. Symmetrically, $\Psi_l=\Psi_l\circ\Ad_{\Pi'}$ when the middle support of $J(\Psi_l^*)$ lies in a plane. A separable generator gives an EB map, and a composite with an EB map is EB. If both outer supports have dimension at most $3$, then $(A\otimes I)J(\Phi_k)(A\otimes I)^*=J(\Phi_k\circ\Ad_{A^\top})$ gives $\Phi_k=\Phi_k'\circ\Ad_{\iota^*}$ with an isometry $\iota\colon\C^3\to\C^{d_1}$ onto a three-dimensional subspace containing the transposed outer support (if $d_1<3$, factor through an isometry $\C^{d_1}\to\C^3$ instead) and $\Phi_k'=\Phi_k\circ\Ad_\iota$ PPT on $\M_3$; likewise $\Psi_l=\Ad_{\iota'}\circ\Psi_l'$. Then $\Psi_l\circ\Phi_k=\Ad_{\iota'}\circ(\Psi_l'\circ\Phi_k')\circ\Ad_{\iota^*}$ is EB by PPT$^2$ for maps on $\M_3$ \cite{CMHW,CYT}. Under (a) every pair of generators contains a member of middle support at most $2$ or a separable one, and under (b) every pair is of one of the three kinds.
\end{proof}

Each cone enlarges the separable one: $\mathrm{QD}_n+\mathrm{SEP}_n\neq\mathrm{SEP}_n$ for $n\ge4$ (PPT entangled states on $\C^4\otimes\C^2$ placed in a two-dimensional middle subspace), and $\mathrm{OR}3_n+\mathrm{SEP}_n\neq\mathrm{SEP}_n$ for $n\ge3$. The condition defining class (a) does not refer to a basis, and class (a) contains factors that are not EB.

\begin{corollary}[given \cite{Henry}]\label{cor:C2}
PPT$^2$ through a qutrit holds for all outer dimensions at most $d$ if and only if $\Psi\circ\Phi$ is EB for every pair with $d_1,d_2\le d$ such that: $\rho$ and $\sigma$ span extreme rays of the PPT cones; both have middle rank $3$; both have rank at least $2$; and at least one of them has outer rank at least $4$.
\end{corollary}

\begin{proof}
Every PPT operator is a finite sum of extreme rays of the (closed, pointed) PPT cone, and $J(\Psi\circ\Phi)$ depends bilinearly on $\rho$ and $\sigma$. An extreme ray of middle rank at most $2$ lies in $\mathrm{QD}$, one of rank $1$ is a product, and a pair with both outer ranks at most $3$ is covered by Theorem~\ref{thm:C1}(b). (With \cite[Corollary~2(2)]{HenryH} it suffices to consider pairs in which both outer ranks are at least $4$.)
\end{proof}

Compressing the outer spaces instead of the middle one gives a bound in terms of the marginals of $W$; it uses only PPT$^2$ for maps on $\M_3$.

\begin{proposition}\label{prop:C3}
Let $W_A:=\Tr_2W$ and $W_B:=\Tr_1W$, and let $\mu_i:=\max\{0,\frac{d_i-3}{3d_i-1}\}$ for $i=1,2$. Then the operator
\[
W+\mu_2\,W_A\otimes I+\mu_1\,I\otimes W_B+\mu_1\mu_2\Tr(W)\,I\otimes I
\]
is separable. For $d_1=d_2=4$ the coefficients are $\mu_1=\mu_2=\frac1{11}$.
\end{proposition}

\begin{proof}
A side with $d_i\le3$ is not compressed: embed $\C^{d_i}$ isometrically into $\C^3$ there ($\mu_i=0$), and if $d_1,d_2\le3$ the claim is PPT$^2$ for maps on $\M_3$. For rank-$3$ projections $A$ on $\C^{d_1}$ and $B$ on $\C^{d_2}$, $(\bar A\otimes B)W(\bar A\otimes B)=J(\Ad_B\circ\Psi\circ\Phi\circ\Ad_A)$ is, up to isometries, the Choi matrix of a composite of two PPT maps on $\M_3$, hence separable \cite{CMHW,CYT}. For Haar-random rank-$3$ projections on $\C^n$, $\mathbb E[\Ad_A]=a_n\,\mathrm{id}+b_n\,\tau_n$ with $a_n=\frac{3(3n-1)}{n(n^2-1)}$ and $b_n=\frac{3(n-3)}{n(n^2-1)}$ (from $a_n+nb_n=\frac3n$ and $n^2a_n+nb_n=9$, as in the proof of Proposition~\ref{prop:HA}), and $\bar A$ is Haar-distributed with $A$. Averaging gives the separable operator $a_{d_1}a_{d_2}W+a_{d_1}b_{d_2}W_A\otimes I+b_{d_1}a_{d_2}I\otimes W_B+b_{d_1}b_{d_2}\Tr(W)\,I\otimes I$, and dividing by $a_{d_1}a_{d_2}$ gives the claim.
\end{proof}

The coefficient $\mu_i$ is optimal for each side among pair-independent averages of compressions of rank at most $3$ and their transposes, by the argument of Theorem~\ref{thm:F1} with the witness $3I-|\Omega\rangle\langle\Omega|$ on $\C^n\otimes\C^n$. The remainder is built from the marginals of $W$, so Proposition~\ref{prop:C3} is not comparable with Proposition~\ref{prop:HA}.

\section{Certificates adapted to one factor}\label{ssec:onesided}
This section carries out the route of Section~\ref{sec:introB} up to rigidity: it studies certificates adapted to one factor and the one-sided constants $\lambda_{\mathrm{QD}}$ and $\Lambda(d)$ they define.

Let $\rho_A:=\Tr_2\rho=\Phi^*(I_3)^\top$ and $R:=\rho_A\otimes I_3$, so that $\rho+\lambda R=J(\Phi+\lambda\,\tau\circ\Phi)$, and define
\[
\lambda_{\mathrm{QD}}(\Phi):=\min\{\lambda\in\mathbb R:\rho+\lambda R\in\mathrm{QD}_{d_1}\}.
\]

\begin{lemma}\label{lem:QDbasic}
\begin{enumerate}
\item $\lambda_{\mathrm{QD}}(\Phi)$ is well defined, and $-\frac13\le\lambda_{\mathrm{QD}}(\Phi)\le\frac15$.
\item (given \cite{Henry}) If $\lambda\ge\lambda_{\mathrm{QD}}(\Phi)$, then $W+\lambda M$ is separable for every PPT map $\Psi\colon\M_3\to\M_{d_2}$ and every $d_2$. In particular $\lambda(\Phi,\Psi)\le\lambda_{\mathrm{QD}}(\Phi)$ for every partner $\Psi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\mathrm{QD}_{d_1}$ is the cone over the compact set of trace-one PPT operators with middle support in some plane (the Grassmannian is compact and support containment is a closed condition), so it is closed. The set of feasible $\lambda$ is closed, it is upward closed because $R\in\mathrm{SEP}\subseteq\mathrm{QD}$, and it is bounded below by $-\frac13$ because $\mathrm{QD}$ consists of positive semidefinite operators and $\Tr(\rho+\lambda R)=(1+3\lambda)\Tr\rho$. By \eqref{eq:MUB}, $\rho+\frac15R=\frac15\sum_k(I\otimes\Pi_k)\rho(I\otimes\Pi_k)$, and each summand is PPT (the congruence by $I\otimes\Pi_k$ commutes with $\Gamma$) with middle support in $\operatorname{ran}\Pi_k$. (b) The operator $\rho+\lambda R\in\mathrm{QD}\subseteq\mathrm{PPT}$ is the Choi matrix of the PPT map $\Phi+\lambda\,\tau\circ\Phi$. By Theorem~\ref{thm:C1}(a), $\Psi\circ(\Phi+\lambda\,\tau\circ\Phi)$ is EB, and its Choi matrix is $W+\lambda M$.
\end{proof}

For a plane $V\subseteq\C^3$ with an isometry $\iota_V\colon\C^2\to\C^3$ onto $V$, let $\rho_V:=(I\otimes\iota_V^*)\rho(I\otimes\iota_V)=J(\Ad_{\iota_V^*}\circ\Phi)$ be the Choi matrix of the compression of $\Phi$ to a qubit.

\begin{theorem}[given \cite{Henry}]\label{thm:PS}
If for some plane $V$ both $\rho_V$ and $\rho_V^\Gamma$ are positive definite, then $\lambda_{\mathrm{QD}}(\Phi)<\frac15$. Hence there is $\varepsilon(\Phi)>0$ such that $W+(\frac15-\varepsilon)M$ is separable for every PPT map $\Psi\colon\M_3\to\M_{d_2}$ and every $d_2$. The same holds with the roles of the factors exchanged, applied to $\Psi^*$.
\end{theorem}

\begin{proof}
The hypothesis implies $\rho_A\succeq\Tr_2\rho_V\succ0$, so $R=(\rho_A^{1/2}\otimes I)(I\otimes I)(\rho_A^{1/2}\otimes I)$ is an interior point of $\mathrm{SEP}\subseteq\mathrm{QD}$: the identity is interior by the separable ball of \cite{GB}, and invertible local congruences preserve $\mathrm{SEP}$. So $\rho+\lambda R$ is interior to $\mathrm{QD}$ for $\lambda>\frac15$, the value is finite by Lemma~\ref{lem:QDbasic}(a), and conic duality \cite{Rockafellar} gives $\lambda_{\mathrm{QD}}(\Phi)=\max\{-\Tr(Z\rho):Z\in\mathrm{QD}^*,\ \Tr(ZR)=1\}$ with attainment. Suppose $\lambda_{\mathrm{QD}}(\Phi)=\frac15$ and let $Z$ be optimal. Then $\Tr(Z(\rho+\frac15R))=0$. By the Haar identity in the proof of Proposition~\ref{prop:HA}, this is an integral over rank-$2$ projections $\Pi$ of $\Tr(Z(I\otimes\Pi)\rho(I\otimes\Pi))$, which is nonnegative (the compressions lie in $\mathrm{QD}$) and continuous in $\Pi$; since the Haar measure on the Grassmannian has full support, it vanishes for every $\Pi$. Now $Z\in\mathrm{QD}^*$ means that $Z_V:=(I\otimes\iota_V^*)Z(I\otimes\iota_V)$ lies in $\mathrm{PPT}^*=\mathrm{PSD}+\mathrm{PSD}^\Gamma$ on $\C^{d_1}\otimes\C^2$ for every plane $V$. Writing $Z_V=P+Q^\Gamma$ with $P,Q\succeq0$ gives $0=\Tr(Z_V\rho_V)=\Tr(P\rho_V)+\Tr(Q\rho_V^\Gamma)$ with both terms nonnegative. On the open set of planes where $\rho_V\succ0$ and $\rho_V^\Gamma\succ0$, which is nonempty by hypothesis (note $\rho_V^\Gamma=(\rho^\Gamma)_V$, as $\Gamma$ acts on the outer factor), this forces $P=Q=0$, so $Z_V=0$. The real and imaginary parts of the entries of $(I\otimes\iota^*)Z(I\otimes\iota)$ are real polynomials in $(\operatorname{Re}\iota,\operatorname{Im}\iota)$ on the connected real-analytic manifold of isometries $\C^2\to\C^3$, and they vanish on an open set, so they vanish identically: $Z_V=0$ for every $V$. Any two vectors of $\C^3$ lie in a common plane, so $Z=0$, which contradicts $\Tr(ZR)=1$. The last sentence follows from $J(\Theta^*)=FJ(\Theta)^\top F$ for Hermiticity-preserving linear maps $\Theta$ ($F$ the swap), since the swap and the full transpose preserve separability.
\end{proof}

\begin{remark}\label{rem:PSscope}
The hypothesis needs $\rank\rho\ge2d_1$ and $\rank\rho^\Gamma\ge2d_1$, but these rank conditions are not sufficient: if $\ker\rho$ contains $u\otimes S$ with $u\in\C^{d_1}$ and $S$ a plane in $\C^3$, every compression $\rho_V$ is singular, since every plane meets $S$. For example, $\rho=(P_{u^\perp}\otimes I)\sigma_1(P_{u^\perp}\otimes I)+(I\otimes P_{S^\perp})\sigma_2(I\otimes P_{S^\perp})$ with $\sigma_i\succ0$ and $\sigma_i^\Gamma\succ0$ is PPT with $\rho_A\succ0$ and ranks $(10,10)$ at $d_1=4$. The hypothesis holds for every $\rho$ in the interior of the PPT cone. We do not know whether it holds generically on each boundary stratum of fixed ranks. The two conditions may be met at different planes: if $\rho_{V_1}\succ0$ and $\rho_{V_2}^\Gamma\succ0$, some $V$ satisfies both, since $\det\rho_V$ and $\det\rho_V^\Gamma$ are nonzero real-analytic functions on a connected manifold. On the set where $\Phi^*(I)\succ0$, $\lambda_{\mathrm{QD}}$ is continuous (upper semicontinuous by the interior point above, lower semicontinuous because $\mathrm{QD}$ is closed), so $\varepsilon(\Phi)$ can be chosen uniformly on compact subsets of the open set where the hypothesis holds.
\end{remark}

The hypothesis of Theorem~\ref{thm:PS} fails at rank-deficient factors such as the residual points of \cite[$\dagger$1]{A}, where every compression $\rho_V$ has a kernel. A finite version of the proof needs only a linear condition. Fix a unitary $U$, let $V_k:=(Uu_k)^\perp$ for the twelve vectors $u_k$ of \eqref{eq:MUB}, and let $\Pi_k^U:=U\Pi_kU^*$ be the projection onto $V_k$; the identities \eqref{eq:MUB} hold for the $\Pi_k^U$ as well. Put $S_k:=\C^{d_1}\otimes V_k$, $K_k:=\ker\rho\cap S_k$ and $K_k':=\ker\rho^\Gamma\cap S_k$, and let
\[
\mathcal L_k:=\{g\in\mathrm{Herm}(S_k):P_{K_k}gP_{K_k}=0,\ P_{K_k'}g^\Gamma P_{K_k'}=0\},
\]
where $\mathrm{Herm}(S)$ is the space of Hermitian operators supported on $S$ and $P_K$ is the orthogonal projection onto $K$ (the partial transpose maps $\mathrm{Herm}(S_k)$ to itself).

\begin{theorem}[given \cite{Henry}]\label{thm:PS2}
If the linear map $\Sigma\colon\bigoplus_k\mathcal L_k\to\mathrm{Herm}(\C^{d_1}\otimes\C^3)$, $(g_k)\mapsto\sum_kg_k$, is surjective, then $\lambda_{\mathrm{QD}}(\Phi)<\frac15$. Hence there is $\varepsilon>0$ such that $W+(\frac15-\varepsilon)M$ is separable for every PPT map $\Psi\colon\M_3\to\M_{d_2}$ and every $d_2$.
\end{theorem}

\begin{proof}
By \eqref{eq:MUB} for the $\Pi_k^U$, $\rho+\frac15R=\sum_k\sigma_k(0)$ with $\sigma_k(0):=\frac15(I\otimes\Pi_k^U)\rho(I\otimes\Pi_k^U)$, which is PPT and supported on $S_k$; inside $S_k$ its kernel is $K_k$ and the kernel of its partial transpose is $K_k'$, because $\rho\succeq0$ and $\rho^\Gamma\succeq0$. For each $k$, the projection $X_k:=I\otimes\Pi_k^U\in\mathrm{Herm}(S_k)$ onto $S_k$ satisfies $X_k^\Gamma=X_k$, so $P_{K_k}X_kP_{K_k}$ and $P_{K_k'}X_k^\Gamma P_{K_k'}$ are the identity on $K_k$ and on $K_k'$. By surjectivity choose $g_k\in\mathcal L_k$ with $\sum_kg_k=\sum_kX_k$, and for $c>0$ put $e_k:=c(X_k-g_k)$; then $\sum_ke_k=0$, $P_{K_k}e_kP_{K_k}=cP_{K_k}X_kP_{K_k}$ and $P_{K_k'}e_k^\Gamma P_{K_k'}=cP_{K_k'}X_k^\Gamma P_{K_k'}$. Let $\delta_k:=-\frac18(I\otimes\Pi_k^U)R(I\otimes\Pi_k^U)+e_k$; since $\sum_k\Pi_k^U=8I$, $\sum_k\delta_k=-R$, and for $c$ large $\delta_k$ is positive definite on $K_k$ and $\delta_k^\Gamma$ on $K_k'$. In the decomposition $S_k=\operatorname{ran}\sigma_k(0)\oplus K_k$, the Schur complement shows that $\sigma_k(\varepsilon):=\sigma_k(0)+\varepsilon\delta_k\succeq0$ for small $\varepsilon>0$, and likewise $\sigma_k(\varepsilon)^\Gamma\succeq0$. One $\varepsilon$ serves all twelve planes, and $\rho+(\frac15-\varepsilon)R=\sum_k\sigma_k(\varepsilon)\in\mathrm{QD}_{d_1}$. The rest is Lemma~\ref{lem:QDbasic}(b).
\end{proof}

\begin{remark}\label{rem:PS2scope}
If all $K_k$ and $K_k'$ vanish, then $\mathcal L_k=\mathrm{Herm}(S_k)$ and $\Sigma$ is onto; if the hypothesis of Theorem~\ref{thm:PS} holds at one plane, it holds on an open dense set of planes, so this happens for almost every $U$. In general $\Sigma$ fails to be onto if and only if some nonzero $Z$ has every compression $Z_k$ in $\mathrm{Herm}(K_k)+\mathrm{Herm}(K_k')^\Gamma$. On each locus where $\dim K_k$, $\dim K_k'$ and $\dim(\mathrm{Herm}(K_k)+\mathrm{Herm}(K_k')^\Gamma)$ are constant, failure is a closed real-algebraic condition (the vanishing of all maximal minors of $\Sigma$); across loci it need not be closed, because the kernels jump when the ranks change. We have not proved that surjectivity holds generically on the relevant strata. Numerically, the map $\Sigma$ has full rank $144$, with a wide margin, at floating-point models of three rank-deficient factors with $d_1=4$ ($\dagger$4). Two of them are residual points of \cite[$\dagger$1]{A}, with kernel dimensions $(2,2)$ at all twelve planes; the third is a factor of ranks $(7,7)$ from a solve flagged as possibly inaccurate, with kernel dimensions $(1,1)$. The kernels are decided at a tolerance, and the exact extreme rays are not known.
\end{remark}

The constant $\varepsilon$ in Theorems~\ref{thm:PS} and~\ref{thm:PS2} depends on $\Phi$. A uniform constant needs control of the degenerate factors; after a normalization it reduces to a pointwise statement. For $n\ge1$ let $T_n$ be the set of operators $\rho\succeq0$ on $\C^n\otimes\C^3$ with $\rho^\Gamma\succeq0$ and $\Tr_2\rho=I_n$, the Choi matrices of PPT channels $\M_n\to\M_3$ (a compact convex set), and let $\Lambda(d)$ be the supremum of $\lambda_{\mathrm{QD}}(\Phi)$ over nonzero PPT maps $\Phi\colon\M_d\to\M_3$. We call $\rho\in T_n$ \emph{rigid} if $\lambda_{\mathrm{QD}}(\rho)=\frac15$; this is unrelated to the rigidity of corners in \cite[Section~5.9]{A}, which every PPT entangled operator of rank $4$ on $\C^3\otimes\C^3$ has (\cite[Theorem~5.30]{A}).

\begin{lemma}\label{lem:U}
\begin{enumerate}
\item If $\rho_A\succ0$, then $(\rho_A^{-1/2}\otimes I)\rho(\rho_A^{-1/2}\otimes I)\in T_{d_1}$ has the same value of $\lambda_{\mathrm{QD}}$. If $\rho_A$ is singular with support $Y$ of dimension $n\ge1$, then $\rho$ is supported on $Y\otimes\C^3$, and $\lambda_{\mathrm{QD}}(\rho)$ equals the value computed on $Y\otimes\C^3\cong\C^n\otimes\C^3$.
\item For $\rho,\rho'\in T_n$, $|\lambda_{\mathrm{QD}}(\rho)-\lambda_{\mathrm{QD}}(\rho')|\le\|\rho-\rho'\|_2$.
\item For PPT $\rho,\rho'$ and $t\in[0,1]$, the value $\lambda_{\mathrm{QD}}(t\rho+(1-t)\rho')$ is at most $\max(\lambda_{\mathrm{QD}}(\rho),\lambda_{\mathrm{QD}}(\rho'))$.
\item $\Lambda(d)=\max_{n\le d}\max\{\lambda_{\mathrm{QD}}(\rho):\rho\text{ an extreme point of }T_n\}$, the maximum is attained, and $\Lambda$ is nondecreasing in $d$. Hence $\Lambda(d)<\frac15$ if and only if no extreme point of $T_n$, $n\le d$, is rigid.
\item (given \cite{Henry}) $\lambda^*(d)\le\Lambda(d)$. In particular, by (d), if no extreme point of $T_n$, $n\le d$, is rigid, then $\lambda^*(d)<\frac15$.
\item For $\rho\in T_n$ and a plane $V$, let $K_V$ and $K_V'$ be the kernels of $\rho_V$ and of $\rho_V^\Gamma$ in $\C^n\otimes\C^2$, and for an operator $Z$ on $\C^n\otimes\C^3$ let $Z_V:=(I\otimes\iota_V^*)Z(I\otimes\iota_V)$. The following are equivalent:
\begin{enumerate}
\item[(i)] $\rho$ is rigid;
\item[(ii)] there is $Z\neq0$ with $Z_V\in\mathrm{PSD}(K_V)+\mathrm{PSD}(K_V')^\Gamma$ for every plane $V$, where $\mathrm{PSD}(K)$ is the set of positive semidefinite operators supported on $K$;
\item[(iii)] there are $A,B\succeq0$, not both zero, with $A\rho=0$, $B\rho^\Gamma=0$ and $\mathcal T^{-1}(A+B^\Gamma)\in\mathrm{QD}_n^*$, where $\mathcal T(X):=\frac5{12}X+\frac1{12}\Tr_2(X)\otimes I_3$ and $\mathcal T^{-1}(Y)=\frac{12}5\bigl(Y-\frac18\Tr_2(Y)\otimes I_3\bigr)$.
\end{enumerate}
\end{enumerate}
\end{lemma}

We do not claim the converse of (e): membership in $\mathrm{QD}$ is only sufficient for the separability of the composites, so $\lambda^*(d)<\frac15$ could hold even if $\Lambda(d)=\frac15$.

\begin{proof}
(a) The congruence $\sigma\mapsto(G\otimes I)\sigma(G\otimes I)^*$ with $G$ invertible preserves PPT operators and middle supports, hence $\mathrm{QD}$, and it maps $\rho+\lambda\rho_A\otimes I$ to $\tilde\rho+\lambda\tilde\rho_A\otimes I$ with $\tilde\rho_A=G\rho_AG^*$; take $G=\rho_A^{-1/2}$. If $\rho_Ax=0$, then $\sum_j\langle x\otimes e_j|\rho|x\otimes e_j\rangle=0$, so $\rho(x\otimes y)=0$ for all $y$. Compressing a $\mathrm{QD}$ decomposition by $P_Y\otimes I$ keeps each summand PPT with the same middle support, so the minimum is the same on $Y\otimes\C^3$, where the marginal is invertible.
(b) On $T_n$, $R=I_n\otimes I_3$. The ball $\{I+X:\|X\|_2\le1\}$ consists of separable operators \cite{GB}, so it lies in $\mathrm{QD}$. If $\rho+\lambda R\in\mathrm{QD}$ and $\delta:=\|\rho'-\rho\|_2>0$, then $\rho'+(\lambda+\delta)R=(\rho+\lambda R)+\delta\bigl(I+(\rho'-\rho)/\delta\bigr)\in\mathrm{QD}$.
(c) $R$ depends linearly on $\rho$, so for each $\lambda$ the set of PPT $\rho$ with $\rho+\lambda R\in\mathrm{QD}$ is a convex cone.
(d) By (a), every value $\lambda_{\mathrm{QD}}(\Phi)$ with $\Phi\neq0$ is a value on some $T_n$ with $n=\rank\Phi^*(I)\le d$, and every element of $T_n$, padded by zeros through an isometry $\C^n\to\C^d$, is the Choi matrix of a PPT map $\M_d\to\M_3$ with the same value. By (b) the maximum over the compact set $T_n$ is attained; writing a maximizer as a convex combination of extreme points \cite{Rockafellar}, (c) shows that one of them is a maximizer.
(e) Lemma~\ref{lem:QDbasic}(b).
(f) By duality, $\mathrm{QD}_n^*$ is the set of $Z$ with $Z_V\in\mathrm{PSD}+\mathrm{PSD}^\Gamma$ on $\C^n\otimes\C^2$ for every plane $V$, and since $R=I$ is interior, $\lambda_{\mathrm{QD}}(\rho)=\max\{-\Tr(Z\rho):Z\in\mathrm{QD}_n^*,\ \Tr(ZR)=1\}$ with attainment. (i)$\Rightarrow$(ii): for an optimal $Z$, $\Tr(Z(\rho+\frac15R))=0$. Every plane belongs to a rotated design as in \eqref{eq:MUB}, and for each such design $\rho+\frac15R$ is $\frac15$ times the sum of the compressions of $\rho$ to its planes, all of which pair nonnegatively with $Z$; so $\Tr(Z_V\rho_V)=0$ for every $V$. Writing $Z_V=a+b^\Gamma$ with $a,b\succeq0$ gives $\Tr(a\rho_V)=\Tr(b\rho_V^\Gamma)=0$, so $a\in\mathrm{PSD}(K_V)$ and $b\in\mathrm{PSD}(K_V')$. (ii)$\Rightarrow$(i): such a $Z$ lies in $\mathrm{QD}_n^*$ and $\Tr(Z_V\rho_V)=0$ for every $V$, so $\Tr(Z(\rho+\frac15R))=0$ by \eqref{eq:MUB}. As $Z\neq0$ lies in $\mathrm{SEP}^*$ and $R$ is interior to $\mathrm{SEP}$, $\Tr(ZR)>0$, so $\Tr(Z(\rho+\lambda R))<0$ for $\lambda<\frac15$. (ii)$\Rightarrow$(iii): $\mathcal T(Z)$ is the average of the compressions of $Z$ over the planes of one design, hence of the form $A+B^\Gamma$ with $A,B\succeq0$, $\Tr(A\rho)=0=\Tr(B\rho^\Gamma)$, and $Z=\mathcal T^{-1}(A+B^\Gamma)$. (iii)$\Rightarrow$(i): $Z:=\mathcal T^{-1}(A+B^\Gamma)$ lies in $\mathrm{QD}_n^*$ and is nonzero, since $A+B^\Gamma=0$ would give $\Tr A+\Tr B=0$; and $\Tr(Z(\rho+\frac15R))=\frac{12}5\Tr(\mathcal T(Z)\rho)=\frac{12}5\bigl(\Tr(A\rho)+\Tr(B\rho^\Gamma)\bigr)=0$, since $\mathcal T$ is self-adjoint and $\mathcal T(\rho)=\frac5{12}(\rho+\frac15R)$. Conclude as in (ii)$\Rightarrow$(i).
\end{proof}

\begin{remark}\label{rem:rigid}
For $d\le2$, PPT operators on $\C^d\otimes\C^3$ are separable, so $\Lambda(2)\le0$. For $d=3$, PPT operators on $\C^3\otimes\C^2$ are separable, so $\mathrm{QD}_3=\mathrm{SEP}_3$ and $\Lambda(3)$ is the largest value of $\min\{\lambda:\rho+\lambda\,I\otimes I\text{ separable}\}$ over PPT channels $\M_3\to\M_3$, a question about two-qutrit PPT states only. Rigid channels are rare in the following sense. By Lemma~\ref{lem:U}(f)(ii), $Z_V=0$ wherever $K_V=K_V'=0$; if this happens at one plane, it happens on an open dense set of planes, hence $Z_V=0$ for all $V$ by continuity, and $Z=0$ as in the proof of Theorem~\ref{thm:PS}. So a rigid $\rho$ has $K_V\neq0$ or $K_V'\neq0$ at every plane, and by Theorem~\ref{thm:PS2} it fails the surjectivity condition for every rotation $U$. Both kernels are needed: by Theorem~\ref{thm:G3} below, a rigid $\rho\in T_n$ has both $\ker\rho$ and $\ker\rho^\Gamma$ meeting $\C^n\otimes V$ for every plane $V$. At $d=3$, heuristically, without special structure this needs both ranks to be at most $5$; a kernel containing $u\otimes S$ as in Remark~\ref{rem:PSscope} meets every $\C^3\otimes V$ with $\dim\ker\rho=2$.
\end{remark}

The operators $Z$ of Lemma~\ref{lem:U}(f)(ii) are controlled by linear algebra once one of the two kernels misses some $\C^n\otimes V$. For a plane $V$ let $P_V$ be the orthogonal projection onto $V$, and for $\rho\in T_n$, with $K_V$, $K_V'$ and $Z_V$ as in Lemma~\ref{lem:U}(f), let $\mathcal Z(\rho)$ be the set of Hermitian operators $Z$ on $\C^n\otimes\C^3$ such that
\[
Z_V\in\mathrm{Herm}(K_V)+\mathrm{Herm}(K_V')^\Gamma\quad\text{for every plane }V.
\]
If $\rho$ is rigid, the operator $Z\neq0$ of Lemma~\ref{lem:U}(f)(ii) lies in $\mathcal Z(\rho)$: it is Hermitian, because every $Z_V$ is and any two vectors of $\C^3$ lie in a common plane, and $\mathrm{PSD}(K)\subseteq\mathrm{Herm}(K)$. Since $\rho\succeq0$, $\rho_Vx=0$ if and only if $\rho(I\otimes\iota_V)x=0$, so $(I\otimes\iota_V)K_V=\ker\rho\cap(\C^n\otimes V)$, and likewise $(I\otimes\iota_V)K_V'=\ker\rho^\Gamma\cap(\C^n\otimes V)$.

\begin{lemma}\label{lem:B4}
Let $n\ge1$ and let $N\subseteq\C^n\otimes\C^3$ be a subspace that contains no subspace $y\otimes S$ with $y\in\C^n$, $y\neq0$, and $S$ a plane. If $Z$ is a Hermitian operator on $\C^n\otimes\C^3$ such that the range of $(I\otimes P_V)Z(I\otimes P_V)$ lies in $N$ for every plane $V$, then $Z=0$.
\end{lemma}

\begin{proof}
For $b=\sum_kb_k\otimes e_k\in\C^n\otimes\C^3$ and $u\in\C^3$ put $b[u]:=(I\otimes u^*)b=\sum_k\bar u_kb_k\in\C^n$, so that $\langle y,b[u]\rangle=\langle y\otimes u,b\rangle$ for $y\in\C^n$. Fix $b\in N^\perp$. For a unit vector $m$ and $V=m^\perp$, the Hermitian operator $(I\otimes P_V)Z(I\otimes P_V)$ has range in $N$, so it vanishes on $N^\perp$; since $(I\otimes P_V)b=b-b[m]\otimes m$, this gives $Z(b-b[m]\otimes m)\in\ker(I\otimes P_V)=\C^n\otimes m$. Hence
\[
F(q,m):=(I\otimes q^*)Z(b[m]\otimes m)-\langle m,m\rangle(I\otimes q^*)Zb\in\C^n
\]
vanishes whenever $\langle q,m\rangle=0$, first for unit $m$ and then for all $m$, as $F(q,cm)=|c|^2F(q,m)$. For fixed $m\neq0$ the maps $q\mapsto F(q,m)$ and $q\mapsto\langle q,m\rangle$ are conjugate-linear and the first vanishes on the kernel of the second, so $F(q,m)=\langle q,m\rangle h(m)$ for some $h(m)\in\C^n$; in particular $m_2F(e_1,m)=m_1F(e_2,m)$ for all $m$. Both sides are polynomials in the independent variables $m_k$, $\bar m_k$, and they agree as polynomials, since a polynomial in $m$ and $\bar m$ that vanishes on $\C^3$ is zero; as $m_1$ and $m_2$ are coprime, $F(e_1,m)=m_1g(m)$ for a polynomial $g$; as $F(e_1,m)$ is linear in $m$ and linear in $\bar m$, $g$ is linear in $\bar m$ and does not depend on $m$, so $g(m)=H\bar m$ for a linear map $H\colon\C^3\to\C^n$. Then $h(m)=H\bar m$ where $m_1\neq0$, and $F(q,m)=\langle q,m\rangle H\bar m$ for all $q,m$ by continuity. Both sides of
\[
(I\otimes q^*)Z(b[u]\otimes w)=\langle u,w\rangle(I\otimes q^*)Zb+\langle q,w\rangle H\bar u
\]
are conjugate-linear in $u$ and linear in $w$, and they agree for $u=w$; by polarization they agree for all $u,w\in\C^3$. Letting $q$ run through a basis gives $Z(b[u]\otimes w)=\langle u,w\rangle Zb+(H\bar u)\otimes w$, so $Z(b[u]\otimes w)\in\C^n\otimes w$ whenever $\langle u,w\rangle=0$.

Fix $w\neq0$. If $y\in\C^n$ is orthogonal to every $b[u]$ with $b\in N^\perp$ and $u\perp w$, then $\langle y\otimes u,b\rangle=0$ for all such $b$ and $u$, so $y\otimes w^\perp\subseteq N$, and $y=0$ by hypothesis. So these vectors $b[u]$ span $\C^n$, and $Z(x\otimes w)\in\C^n\otimes w$ for every $x\in\C^n$, that is, $Z(x\otimes w)=(L_wx)\otimes w$ with $L_w$ linear. For linearly independent $w_1,w_2$, comparing $(L_{w_1+w_2}x)\otimes(w_1+w_2)$ with $Z(x\otimes w_1)+Z(x\otimes w_2)=(L_{w_1}x)\otimes w_1+(L_{w_2}x)\otimes w_2$ gives $L_{w_1}=L_{w_1+w_2}=L_{w_2}$, and $L_{cw}=L_w$ for $c\neq0$. So $L_w=L$ for all $w\neq0$, and $Z=L\otimes I_3$ with $L$ Hermitian. Now $(I\otimes P_V)Z(I\otimes P_V)=L\otimes P_V$ has range $\operatorname{ran}L\otimes V\subseteq N$ for every plane $V$; two planes span $\C^3$, so $\operatorname{ran}L\otimes\C^3\subseteq N$, and $L=0$ by hypothesis.
\end{proof}

\begin{theorem}\label{thm:G3}
Let $n\ge1$ and $\rho\in T_n$. If $\ker\rho^\Gamma\cap(\C^n\otimes V_0)=\{0\}$ or $\ker\rho\cap(\C^n\otimes V_0)=\{0\}$ for some plane $V_0$, then $\mathcal Z(\rho)=\{0\}$. In particular $\rho$ is not rigid.
\end{theorem}

\begin{proof}
Suppose first that $\ker\rho^\Gamma\cap(\C^n\otimes V_0)=\{0\}$, that is, $(\rho^\Gamma)_{V_0}\succ0$. The function $\iota\mapsto\det\bigl((I\otimes\iota^*)\rho^\Gamma(I\otimes\iota)\bigr)$ is a real polynomial in $(\operatorname{Re}\iota,\operatorname{Im}\iota)$ on the connected real-analytic manifold of isometries $\iota\colon\C^2\to\C^3$, and it is nonzero at an isometry onto $V_0$, so it is nonzero on an open dense set $\mathcal U$ of isometries. Let $Z\in\mathcal Z(\rho)$ and $N:=\ker\rho$. For $\iota\in\mathcal U$ and $V=\operatorname{ran}\iota$ we have $K_V'=0$, so $Z_V\in\mathrm{Herm}(K_V)$, and $(I\otimes P_V)Z(I\otimes P_V)=(I\otimes\iota)Z_V(I\otimes\iota)^*$ has range in $(I\otimes\iota)K_V\subseteq N$. The entries of $P_{N^\perp}(I\otimes\iota\iota^*)Z(I\otimes\iota\iota^*)$ are polynomials in $(\operatorname{Re}\iota,\operatorname{Im}\iota)$ that vanish on $\mathcal U$, hence everywhere: the range of $(I\otimes P_V)Z(I\otimes P_V)$ lies in $N$ for every plane $V$. Moreover, $N$ contains no subspace $y\otimes S$ with $y\neq0$ and $S$ a plane. Otherwise, for $s\in S$,
\[
\langle\bar y\otimes s|\rho^\Gamma|\bar y\otimes s\rangle=\Tr\bigl((|\bar y\rangle\langle\bar y|\otimes|s\rangle\langle s|)^\Gamma\rho\bigr)=\langle y\otimes s|\rho|y\otimes s\rangle=0,
\]
so $\bar y\otimes S\subseteq\ker\rho^\Gamma$, as $\rho^\Gamma\succeq0$; since $S$ meets every plane, $\ker\rho^\Gamma$ would meet $\C^n\otimes V_0$. Lemma~\ref{lem:B4} gives $Z=0$. If instead $\ker\rho\cap(\C^n\otimes V_0)=\{0\}$, the first case applies to $\rho^\Gamma$, which lies in $T_n$ because $\Tr_2\rho^\Gamma=(\Tr_2\rho)^\top$: the roles of $K_V$ and $K_V'$ are exchanged, and $Z\in\mathcal Z(\rho)$ if and only if $Z^\Gamma\in\mathcal Z(\rho^\Gamma)$, since $(Z^\Gamma)_V=(Z_V)^\Gamma$ and $\Gamma$ is an involution. So $\mathcal Z(\rho)=\{0\}$, and $\rho$ is not rigid, since for a rigid $\rho$ the operator $Z\neq0$ of Lemma~\ref{lem:U}(f)(ii) lies in $\mathcal Z(\rho)$.
\end{proof}

\begin{remark}\label{rem:G3filter}
The hypothesis of Theorem~\ref{thm:G3} is invariant under the outer congruences of Lemma~\ref{lem:U}(a). For invertible $G$, the operator $\rho'=(G\otimes I)\rho(G\otimes I)^*$ has $\rho'^\Gamma=(\bar G\otimes I)\rho^\Gamma(\bar G\otimes I)^*$, so $\ker\rho'=((G^*)^{-1}\otimes I)\ker\rho$ and $\ker\rho'^\Gamma=((G^\top)^{-1}\otimes I)\ker\rho^\Gamma$, and invertible maps of the form $A\otimes I$ preserve each $\C^n\otimes V$. Hence, by Lemma~\ref{lem:QDbasic}(a), Lemma~\ref{lem:U}(a) and Theorem~\ref{thm:G3}, $\lambda_{\mathrm{QD}}(\rho)<\frac15$ for every PPT operator $\rho$ on $\C^n\otimes\C^3$ with $\rho_A\succ0$ such that $\ker\rho$ or $\ker\rho^\Gamma$ misses some $\C^n\otimes V$.
\end{remark}

\begin{remark}\label{rem:B4hyp}
Some hypothesis on $N$ is needed in Lemma~\ref{lem:B4}: if $N=y\otimes\C^3$, every $Z=|y\rangle\langle y|\otimes X$ with $X$ Hermitian satisfies the range condition. For $n\ge3$ it is not enough that $N$ contains no subspace $y\otimes\C^3$ with $y\neq0$. Let $\Omega_3:=\sum_{k=1}^3e_k\otimes e_k\in\C^n\otimes\C^3$, let $P_3$ be the projection onto the span of $e_1,e_2,e_3$ in $\C^n$, and let $N$ be the orthogonal complement of $\Omega_3$ in $\operatorname{ran}P_3\otimes\C^3$. Then $N$ contains no $y\otimes\C^3$ with $y\neq0$, since $\langle\Omega_3,y\otimes t\rangle=\sum_{k\le3}y_kt_k$. But $Z:=P_3\otimes I-\frac12|\Omega_3\rangle\langle\Omega_3|\neq0$, and for every plane $V$ the Hermitian operator $(I\otimes P_V)Z(I\otimes P_V)$ is supported on $\operatorname{ran}P_3\otimes\C^3$ and annihilates $\Omega_3$, because $\langle\Omega_3|(I\otimes P_V)|\Omega_3\rangle=\Tr P_V=2$; so its range lies in $N$.
\end{remark}

\begin{corollary}\label{cor:G3core}
Let $d\ge4$. Then $\Lambda(d)<\frac15$ if and only if no extreme point $\rho$ of $T_n$ with $4\le n\le d$ such that both $\ker\rho$ and $\ker\rho^\Gamma$ meet $\C^n\otimes V$ for every plane $V$ is rigid.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:U}(d), $\Lambda(d)<\frac15$ if and only if no extreme point of $T_n$ with $n\le d$ is rigid. For $n\le3$ no element of $T_n$ is rigid (Theorem~\ref{thm:D3}), and for $4\le n\le d$ an extreme point outside the stated class is not rigid by Theorem~\ref{thm:G3}.
\end{proof}

\begin{remark}\label{rem:core}
Let $\rho\in T_n$. If $\dim\ker\rho\ge n+1$, then $\ker\rho$ meets every $\C^n\otimes V$, since $(n+1)+2n>3n$; so every extreme point of $T_4$ with both ranks at most $7$ belongs to the class of Corollary~\ref{cor:G3core}. If $\dim\ker\rho=r\le n$ and $k_1,\dots,k_r$ is a basis of $\ker\rho$, then $\ker\rho$ meets $\C^n\otimes m^\perp$ if and only if the $n\times r$ matrix $\mathcal M(m):=[(I\otimes m^*)k_1,\dots,(I\otimes m^*)k_r]$ has rank less than $r$; so $\ker\rho$ meets every $\C^n\otimes V$ if and only if the space $\{\mathcal M(m):m\in\C^3\}$, which is at most $3$-dimensional, consists of matrices of rank less than $r$. Extreme points of $T_n$ satisfy $\rank(\rho)^2+\rank(\rho^\Gamma)^2\le10n^2$: the Hermitian $X$ with $\operatorname{ran}X\subseteq\operatorname{ran}\rho$, $\operatorname{ran}X^\Gamma\subseteq\operatorname{ran}\rho^\Gamma$ and $\Tr_2X=0$ form a real space of dimension at least $\rank(\rho)^2+\rank(\rho^\Gamma)^2-10n^2$, and $\rho\pm\varepsilon X\in T_n$ for such $X$ and small $\varepsilon$.
\end{remark}

\section{Exact certificates beyond the constant}\label{ssec:certs}
This section gives exact certificates at explicit factors, built from factorizations through $\M_2$ adapted to the pair or to one factor; their data are listed in [Supp, S1], and Appendix~\ref{app:certs} describes the checks.

\begin{theorem}\label{thm:CERT}
Let $\Phi_Q\colon\M_4\to\M_3$ and $\Psi_Q\colon\M_3\to\M_4$ be the maps with the Gaussian-rational Choi matrices given in [Supp, S1], and put $W_Q:=J(\Psi_Q\circ\Phi_Q)$ and $M_Q:=\Phi_Q^*(I)^\top\otimes\Psi_Q(I)$.
\begin{enumerate}
\item $\Phi_Q$ and $\Psi_Q$ are PPT: their Choi matrices and the partial transposes of these are positive definite.
\item (given \cite{Henry}) $W_Q-\frac1{20}M_Q$ is separable. In particular $W_Q$ is separable.
\end{enumerate}
\end{theorem}

\begin{proof}
The data contain Gaussian-rational linear maps $A_k\colon\M_3\to\M_2$ and $B_k\colon\M_2\to\M_3$, $k=1,\dots,12$, with $\sum_kB_k\circ A_k=\mathrm{id}-\frac1{20}\tau$ exactly, such that every $A_k\circ\Phi_Q$ and every $\Psi_Q\circ B_k$ is PPT with positive definite Choi matrix and partial transpose; together with (a) this is checked in exact arithmetic ($\dagger$1). By \cite{Henry} each $\Psi_Q\circ B_k\circ A_k\circ\Phi_Q$ is EB, so $W_Q-\frac1{20}M_Q=\sum_kJ(\Psi_Q\circ B_k\circ A_k\circ\Phi_Q)$ is separable. Since $\Phi_Q^*(I)$ and $\Psi_Q(I)$ are positive definite, $M_Q$ is a product of positive operators, and $W_Q$ is separable.
\end{proof}

The factors are strictly PPT perturbations, of size about $10^{-6}$, of numerically extreme points of rank $7$ of the PPT cones on $\C^4\otimes\C^3$, obtained by minimizing random linear objectives over PPT states with marginal floors. The maps $A_k$ and $B_k$ are far from completely positive (their Choi matrices have eigenvalues down to $-5.2$ and $-3.9$), and since $\sum_kB_k\circ A_k=\mathrm{id}-\frac1{20}\tau$ is an identity of maps, Theorem~\ref{thm:F1} shows that not all $B_k\circ A_k$ lie in $\mathcal K$.

For a single factor, Lemma~\ref{lem:QDbasic} turns a decomposition $\mathrm{id}+\lambda\tau=\sum_k\Ad_{\iota_k}\circ A_k$ with isometries $\iota_k\colon\C^2\to\C^3$ and $A_k\circ\Phi$ PPT into a certificate for every partner, since each $\Psi\circ\Ad_{\iota_k}$ is PPT.

\begin{theorem}\label{thm:CERT1S}
Let $\Phi_Q\colon\M_4\to\M_3$ now be the map with the Gaussian-rational Choi matrix given in [Supp, S1] for this theorem; it is a strictly PPT perturbation, of size about $10^{-6}$, of a residual point of \cite[$\dagger$1]{A}, the one obtained from start $1$, which we call $s_1$ (likewise $s_3$, $s_{17}$ below).
\begin{enumerate}
\item $J(\Phi_Q)$ and $J(\Phi_Q)^\Gamma$ are positive definite.
\item (given \cite{Henry}) For every PPT map $\Psi\colon\M_3\to\M_{d_2}$ and every $d_2$, $J(\Psi\circ\Phi_Q)+\frac1{10}\Phi_Q^*(I)^\top\otimes\Psi(I)$ is separable; also $\lambda_{\mathrm{QD}}(\Phi_Q)\le\frac1{10}$.
\item (given \cite{Henry}) The same holds with $\Phi_Q$ replaced by any Hermiticity-preserving linear map $\Phi\colon\M_4\to\M_3$ with $\|J(\Phi)-J(\Phi_Q)\|_2\le1791/10^8$.
\end{enumerate}
\end{theorem}

\begin{proof}
The data contain isometries $\iota_k\colon\C^2\to\C^3$ with entries in $\mathbb Q(i)$ and Hermiticity-preserving linear maps $A_k\colon\M_3\to\M_2$ with entries in $\mathbb Q(i)$, $k=1,\dots,16$, such that $\sum_k\Ad_{\iota_k}\circ A_k=\mathrm{id}+\frac1{10}\tau$ exactly and, for every $k$, $X_k:=J(A_k\circ\Phi_Q)$ satisfies $X_k-\frac1{6250}I\succ0$ and $X_k^\Gamma-\frac1{6250}I\succ0$; moreover $(1791/10^8)^2\max_k\|J(A_k)\|_2^2\le(1/6250)^2$, with $\max_k\|J(A_k)\|_2^2=79.750126\ldots$. All of this, and (a), is checked in exact arithmetic ($\dagger$2). For (b), every $A_k\circ\Phi_Q$ is PPT and every $\Psi\circ\Ad_{\iota_k}$ is PPT, so each $\Psi\circ\Ad_{\iota_k}\circ A_k\circ\Phi_Q$ is EB by \cite{Henry}, and summing gives the claim; moreover $\rho+\frac1{10}R=\sum_k(I\otimes\iota_k)X_k(I\otimes\iota_k)^*\in\mathrm{QD}_4$. For (c), let $\Delta:=J(\Phi)-J(\Phi_Q)$, which is Hermitian. Then $J(A_k\circ\Phi)-X_k=(\mathrm{id}\otimes A_k)(\Delta)$, and
\[
\|(\mathrm{id}\otimes A_k)(\Delta)\|_\infty\le\|(\mathrm{id}\otimes A_k)(\Delta)\|_2\le\|J(A_k)\|_2\,\|\Delta\|_2,
\]
because the operator norm of $\mathrm{id}\otimes A_k$ on Hilbert--Schmidt operators equals that of $A_k$, which is at most the Frobenius norm of its matrix, and that equals $\|J(A_k)\|_2$. The partial transpose preserves $\|\cdot\|_2$, so the same bound holds for the partial transposes. By Weyl's inequality, $J(A_k\circ\Phi)$ and its partial transpose have least eigenvalues greater than $\frac1{6250}-\|J(A_k)\|_2\|\Delta\|_2\ge0$, and the proof of (b) applies.
\end{proof}

Numerically, with $J(s_1)$ the stored point rescaled to trace $3$, the eigenvalues of $J(\Phi_Q)-J(s_1)$ are all about $9.79\times10^{-7}$. The stored floating-point point, made Hermitian and multiplied by $3$, lies at distance $3.397\times10^{-6}\le341/10^8$ from $J(\Phi_Q)$ ($\dagger$2), so Theorem~\ref{thm:CERT1S}(c) covers it and every Hermitian point within $1.45\times10^{-5}$ of it. We have not certified that the exact extreme ray near $s_1$ lies in this ball. Since $\Phi_Q$ is strictly PPT of full rank, Theorem~\ref{thm:PS} already gives $\lambda_{\mathrm{QD}}(\Phi_Q)<\frac15$; Theorem~\ref{thm:CERT1S} adds the explicit constant $\frac1{10}$ and a ball of explicit radius.

\section{Numerical observations}\label{ssec:beyondnum}
This section defines the pair-adapted constant $\lambda_{\mathrm{PF}}$ and reports floating-point values of it and of one-sided constants at residual and numerically extreme points; these values are not used in any proof. For a pair $(\Phi,\Psi)$ let $\mathcal A_\Phi$ be the set of linear maps $A\colon\M_3\to\M_2$ with $A\circ\Phi$ PPT, $\mathcal B_\Psi$ the set of linear maps $B\colon\M_2\to\M_3$ with $\Psi\circ B$ PPT, and
\[
\lambda_{\mathrm{PF}}(\Phi,\Psi):=\inf\bigl\{\lambda:\mathrm{id}+\lambda\tau\in\overline{\operatorname{cone}}\{B\circ A:A\in\mathcal A_\Phi,\ B\in\mathcal B_\Psi\}\bigr\}.
\]
By \cite{Henry}, $\lambda(\Phi,\Psi)\le\lambda_{\mathrm{PF}}(\Phi,\Psi)$, and $\lambda_{\mathrm{PF}}\le\frac15$ because $\mathcal K$ is contained in the cone. These are the factorizations of Theorem~\ref{thm:CERT}. When $d_1d_2>9$ the map $L_{\Phi,\Psi}$ is not onto, since $81<d_1^2d_2^2$, so these factorizations are a genuine restriction. At a residual point of \cite[$\dagger$1]{A} one has $\lambda(\Phi,\Psi)\ge0$: there $W\sum_i|ii\rangle=0$ (\cite[Section~9]{A}) while $M\succ0$.

\begin{itemize}
\item[$\dagger$5] Alternating semidefinite programs over twelve factorizations, with the factors bounded in Frobenius norm by $10$, reach $\lambda_{\mathrm{PF}}\le0.0030$, $0.0018$ and $0.0207$ at the residual points $s_1$, $s_3$ and $s_{17}$ of \cite[$\dagger$1]{A}. These values are approximate: the solver flagged every iterate as possibly inaccurate, and the PPT constraints and the identity hold up to residuals of at most about $3\times10^{-5}$ ([Supp, S1] lists them). The factors are far from completely positive and several sit at or near the norm bound, so the infimum, if it is $0$, may require unbounded factors. At the pair $\Phi=\Psi=\mathrm{id}+2\tau$ on $\M_3$, where $W+\lambda M=|\Omega\rangle\langle\Omega|+(16+49\lambda)\,I\otimes I$ is isotropic, so that $\lambda(\Phi,\Psi)=-\frac{15}{49}$, the same method (without the iterate check of [Supp, S1]) reaches $-0.30604$.
\item[$\dagger$6] One-sided certificates with twelve fixed planes: the least $\lambda$ with $\mathrm{id}+\lambda\tau=\sum_k\Ad_{\iota_k}\circ A_k$ and $A_k\circ\Phi$ PPT, an upper bound on $\lambda_{\mathrm{QD}}(\Phi)$, lies between $0.043$ and $0.085$ at eleven factors with $d_1=4$ (five residual points of \cite[$\dagger$1]{A} and six numerically extreme points of rank $6$ or $7$); the solver flagged every solve as possibly inaccurate, and the five values whose verified PPT violations exceed $10^{-5}$ are approximate.
\item[$\dagger$7] Decompositions into PPT pieces on fixed sets of planes bound $\lambda_{\mathrm{QD}}$ from above, and the bound depends on how well the planes cover $\C^3$: for a pure product state, whose true value is $0$, the bounds are $0.046$, $0.035$ and $0.0063$ with $12$, $36$ and $112$ planes; at $s_1$ they are $0.0435$, $0.0303$ and $0.0148$. So the values of $\dagger$6 mainly measure the plane sets, and at $s_1$ the one-sided constant appears to be about $0.01$.
\end{itemize}

These observations are consistent with $\Lambda(4)$ being well below $\frac15$, but they do not bound it: Lemma~\ref{lem:U} reduces a uniform bound to the extreme channels, and the tested factors are few. Searches over $T_4$, the Choi matrices of PPT channels $\M_4\to\M_3$, are reported at the end of Section~\ref{ssec:d3}.

\begin{table}[ht]
\caption{The computational facts. Exact facts are proved in Lean (Appendix~\ref{app:lean}); numerical facts are not used in any proof. For each fact, [Supp, S1] gives its deposit folder, the commands that rerun it and the expected outputs.}\label{tab:verify4}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}}
\toprule
Fact & Content & Kind & Deposit folder\\
\midrule
$\dagger$1 & certificate of Theorem~\ref{thm:CERT} & exact & \texttt{sec10/cert\_10\_17}\\
$\dagger$2 & certificate of Theorem~\ref{thm:CERT1S} & exact & \texttt{sec10/cert\_10\_18}\\
$\dagger$3 & the operators $X$ and $O$ of Proposition~\ref{prop:K1} & exact & \texttt{sec10/prop\_10\_6}\\
$\dagger$4 & rank of $\Sigma$ at three factors (Remark~\ref{rem:PS2scope}) & numerical & \texttt{sec10/thm\_10\_13}\\
$\dagger$5 & $\lambda_{\mathrm{PF}}$ at residual points (Section~\ref{ssec:beyondnum}) & numerical & \texttt{sec10/d29}\\
$\dagger$6 & one-sided bounds with twelve planes (Section~\ref{ssec:beyondnum}) & numerical & \texttt{sec10/d30}\\
$\dagger$7 & dependence on the plane sets (Section~\ref{ssec:beyondnum}) & numerical & \texttt{sec10/d31}\\
$\dagger$8 & certificates of Remark~\ref{rem:D3tiles} & exact & \texttt{sec10/cert\_d3}\\
$\dagger$9 & search over $T_3$ with a weaker relaxation (Section~\ref{ssec:d3}) & numerical & \texttt{sec10/d33}\\
$\dagger$10 & certificate of Theorem~\ref{thm:L3} & exact & \texttt{sec10/cert\_lam3}\\
$\dagger$11 & certificate of Remark~\ref{rem:L3tiles} & exact & \texttt{sec10/cert\_tiles\_lb}\\
$\dagger$12 & search over $T_3$ for $\Lambda(3)$ (Section~\ref{ssec:d3}) & numerical & \texttt{sec10/num\_lam3}\\
$\dagger$13 & searches over $T_4$ and $T_5$ (Section~\ref{ssec:d3}) & numerical & \texttt{sec10/num\_lam4}\\
\bottomrule
\end{tabular}
\end{table}

\section{The constant at \texorpdfstring{$d=3$}{d=3}}\label{ssec:d3}
This section shows that no PPT channel $\M_n\to\M_3$ with $n\le3$ is rigid and bounds $\Lambda(3)$ from below.

\begin{theorem}\label{thm:D3}
No element of $T_n$ with $n\le3$ is rigid. Hence $\Lambda(3)<\frac15$.
\end{theorem}

\begin{corollary}[given \cite{Henry}]\label{cor:D3}
$\lambda^*(3)\le\Lambda(3)<\frac15$. In particular, for every PPT map $\Phi\colon\M_3\to\M_3$, every $d_2$ and every PPT map $\Psi\colon\M_3\to\M_{d_2}$, the operator $W+\Lambda(3)\,M$ is separable.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:QDbasic}(b) and Theorem~\ref{thm:D3}, since $\lambda_{\mathrm{QD}}(\Phi)\le\Lambda(3)$ for every nonzero PPT map $\Phi\colon\M_3\to\M_3$.
\end{proof}

The proof of Theorem~\ref{thm:D3} is in Appendix~\ref{app:proofD3}; it uses no computation, and its constant is not explicit. By Lemma~\ref{lem:U}(a)--(c) and the decomposition of PPT operators on $\C^3\otimes\C^3$ into extreme rays (which does not use \cite{Henry}), it suffices to show that no PPT entangled extreme ray $\rho$ with $\rho_A\succ0$ is rigid; such a $\rho$ has $(\rank\rho,\rank\rho^\Gamma)$ among $(4,4)$, $(5,5)$, $(5,6)$, $(6,5)$, $(5,7)$, $(7,5)$, $(6,6)$ (Proposition~\ref{C:D1.2}). For a rigid $\rho$, Lemma~\ref{lem:U}(f) gives a block-positive $Z\neq0$ with $\Tr(Z\rho)<0$ whose compressions to the subspaces $\C^3\otimes V$ are supported on the kernels of $\rho$ and $\rho^\Gamma$. The classification of rank-$4$ PPT entangled states \cite{CD} and of linear spaces of matrices of bounded rank \cite{Atkinson,EH} limits the possible kernels, and each case yields a vanishing slice of $Z$ (so $Z$ would be decomposable), a product subspace in a kernel (so $\rho$ would be separable), or a contradiction with extremality or with the fact that both kernels meet every $\C^3\otimes V$.

\begin{remark}\label{rem:D3tiles}
At explicit rank-deficient points the constant is well below $\frac15$. Let $\rho_T=\frac14(I-P)$ be the state defined before \cite[Theorem~7.10]{A}, where $P$ is the projection onto the span of the Tiles basis \cite{BDMSST}; $\rho_T$ is a PPT entangled state of rank $4$. Let $\rho_H=(I\otimes H)\rho_T(I\otimes H)^*$ with $H=\left(\begin{smallmatrix}5&0&0\\1&1&0\\0&2&1\end{smallmatrix}\right)$. For $\rho=\rho_T$ and for $\rho=\rho_H$ there are isometries $\iota_k\colon\C^2\to\C^3$ and $6\times6$ matrices $X_k$, $k=1,\dots,18$, all with entries in $\mathbb Q(i)$, such that $X_k\succ0$, $X_k^\Gamma\succ0$ and
\[
\textstyle\sum_k(I\otimes\iota_k)X_k(I\otimes\iota_k)^*=\rho+\frac1{10}\,\rho_A\otimes I
\]
exactly ($\dagger$8). Each summand is PPT with middle support in a plane, so $\lambda_{\mathrm{QD}}(\rho)\le\frac1{10}$ at both points and, by Lemma~\ref{lem:U}(a), at their normalizations in $T_3$. Appendix~\ref{app:certsD3} describes the data and the checks.
\end{remark}

Lower bounds on $\Lambda(3)$ come from the dual form of the PPT symmetric extension test of level~$2$ \cite{DPS}, the level-$2$ test for short. Let $f_{11},f_{22},f_{33},f_{12},f_{13},f_{23}$ be the standard basis of $\C^6$, in this order, let $\xi\colon\C^6\to\C^3\otimes\C^3$ be the real linear map with $\xi(f_{ii})=e_i\otimes e_i$ and $\xi(f_{ij})=e_i\otimes e_j+e_j\otimes e_i$ for $i<j$, whose range is the symmetric subspace $\mathrm{Sym}^2(\C^3)$, and let $\Xi:=I_3\otimes\xi\colon\C^3\otimes\C^6\to\C^3\otimes\C^3\otimes\C^3$. As before, ${}^\Gamma$ is the partial transpose of the first factor, here on $\C^3\otimes\C^6$ and on $\C^3\otimes\C^3\otimes\C^3$; let ${}^{\Gamma_3}$ be that of the third factor of $\C^3\otimes\C^3\otimes\C^3$.

\begin{lemma}\label{lem:DL}
Let $Z$ be a Hermitian operator on $\C^3\otimes\C^3$, and let $Q_0,Q_1\succeq0$ on $\C^3\otimes\C^6$ and $Q_2\succeq0$ on $\C^3\otimes\C^3\otimes\C^3$ satisfy
\[
\Xi^*(Z\otimes I_3)\Xi=Q_0+Q_1^\Gamma+\Xi^*Q_2^{\Gamma_3}\Xi.
\]
Then $\Tr(Z\sigma)\ge0$ for every separable $\sigma$ on $\C^3\otimes\C^3$.
\end{lemma}

\begin{proof}
Let $\sigma=\sum_ip_i|a_i\rangle\langle a_i|\otimes|b_i\rangle\langle b_i|$ with $p_i\ge0$ and $\|b_i\|=1$, and put $S':=\sum_ip_i|a_i\rangle\langle a_i|\otimes|b_i\rangle\langle b_i|\otimes|b_i\rangle\langle b_i|$. Then $\Tr_3S'=\sigma$, and $S'$ is supported on $\operatorname{ran}\Xi$, so $S'=\Xi S\Xi^*$ with $S:=\Xi^+S'(\Xi^+)^*\succeq0$, where $\Xi^+:=(\Xi^*\Xi)^{-1}\Xi^*=I_3\otimes\xi^+$ with $\xi^+:=(\xi^*\xi)^{-1}\xi^*$. Using $\Tr(XY^\Gamma)=\Tr(X^\Gamma Y)$, the same for ${}^{\Gamma_3}$, and $\Xi S\Xi^*=S'$, we get
\[
\Tr(Z\sigma)=\Tr\bigl(S'(Z\otimes I_3)\bigr)=\Tr(SQ_0)+\Tr(S^\Gamma Q_1)+\Tr(S'^{\Gamma_3}Q_2).
\]
Congruence by $I_3\otimes\xi^+$ commutes with the partial transpose of the first factor, so $S^\Gamma=\Xi^+S'^\Gamma(\Xi^+)^*$ with $S'^\Gamma=\sum_ip_i|\bar a_i\rangle\langle\bar a_i|\otimes|b_i\rangle\langle b_i|\otimes|b_i\rangle\langle b_i|\succeq0$; and $S'^{\Gamma_3}=\sum_ip_i|a_i\rangle\langle a_i|\otimes|b_i\rangle\langle b_i|\otimes|\bar b_i\rangle\langle\bar b_i|\succeq0$. So all three terms are nonnegative.
\end{proof}

\begin{theorem}\label{thm:L3}
Let $\rho_q$ be the real symmetric $9\times9$ matrix with entries in $2^{-40}\mathbb Z$ of Appendix~\ref{app:certsL3}. Then $\rho_q\succ0$ and $\rho_q^\Gamma\succ0$, so $\rho_q$ is the Choi matrix of a PPT map $\M_3\to\M_3$, and $\lambda_{\mathrm{QD}}(\rho_q)\ge\frac{59}{500}$. Hence
\[
0.118=\tfrac{59}{500}\le\Lambda(3)<\tfrac15.
\]
\end{theorem}

\begin{proof}
The exact checks of Appendix~\ref{app:certsL3} ($\dagger$10) give $\rho_q\succ0$, $\rho_q^\Gamma\succ0$ and $\rho_A=\Tr_2\rho_q\succ0$, and real symmetric rational matrices $Z$, $Q_0$, $Q_1$, $Q_2$ with $Q_0,Q_1,Q_2\succ0$ that satisfy the identity of Lemma~\ref{lem:DL} entrywise, together with $\Tr(ZR)>0$ and $-\Tr(Z\rho_q)\ge\frac{59}{500}\Tr(ZR)$, where $R=\rho_A\otimes I$. If $\rho_q+\lambda R\in\mathrm{QD}_3$, then $\rho_q+\lambda R$ is separable by Remark~\ref{rem:rigid}, and Lemma~\ref{lem:DL} gives $0\le\Tr(Z\rho_q)+\lambda\Tr(ZR)$, so $\lambda\ge\frac{59}{500}$. As $\rho_q$ is the Choi matrix of a nonzero PPT map $\M_3\to\M_3$, $\Lambda(3)\ge\lambda_{\mathrm{QD}}(\rho_q)$. The upper bound is Theorem~\ref{thm:D3}.\end{proof}

By Lemma~\ref{lem:U}(a), the PPT channel with Choi matrix $\tilde\rho_q:=(\rho_A^{-1/2}\otimes I)\rho_q(\rho_A^{-1/2}\otimes I)\in T_3$ has the same value, so $\tilde\rho_q+\lambda\,I\otimes I$ is not separable for $\lambda<\frac{59}{500}$; thus this channel alone gives the lower bound $\Lambda(3)\ge0.118$ of Theorem~B. In particular, certificates adapted to one factor cannot give a constant below $0.118$ at $d_1=3$, although $\lambda(\Phi,\Psi)\le0$ for every pair with $d_1=3$, by \cite{CMHW,CYT} for $d_2\le3$ and by \cite[Corollary~2(2)]{HenryH} for all $d_2$.

\begin{remark}\label{rem:L3tiles}
At the Tiles state of Remark~\ref{rem:D3tiles}, $\frac1{20}\le\lambda_{\mathrm{QD}}(\rho_T)\le\frac1{10}$. The upper bound is Remark~\ref{rem:D3tiles}. The lower bound follows as in the proof of Theorem~\ref{thm:L3} from rational matrices $Z$, $Q_0$, $Q_1$, $Q_2$ for $\rho_T$ with $Q_0,Q_1,Q_2\succ0$, the identity of Lemma~\ref{lem:DL}, $\Tr(ZR)>0$ and $-\Tr(Z\rho_T)\ge\frac1{20}\Tr(ZR)$, checked exactly together with $\Tr_2\rho_T\succ0$ ($\dagger$11).
\end{remark}

All values in this paragraph are numerical. They suggest that the bound of Theorem~\ref{thm:L3} is close to $\Lambda(3)$. An alternating search over $T_3$ that uses the level-$2$ test of Lemma~\ref{lem:DL} reaches $0.1188$ from four of five starts, at points of ranks $(5,5)$. The matrix $\rho_q$ is such a point, shifted by $2^{-20}I$ and rounded to the grid $2^{-40}$, and at $\rho_q$ the level-$2$ lower bound and an upper bound from PPT pieces on $60$ random planes both round to $0.11877$ ($\dagger$12). A weaker relaxation uses a swap-invariant extension that need not be supported on $\C^3\otimes\mathrm{Sym}^2(\C^3)$ and is PPT only for the partial transpose of the first factor. With it, the search stops at points of ranks $(4,4)$ where $\lambda_{\mathrm{QD}}\ge0.0505$, and at such a point $60$ random planes give $\lambda_{\mathrm{QD}}\le0.093$ ($\dagger$9). For $d=4$, where $\mathrm{QD}_4\neq\mathrm{SEP}_4$, searches over $T_4$ bound $\lambda_{\mathrm{QD}}$ by PPT pieces on planes and find no larger value: five starts end at points where these bounds are $0.1186$ to $0.1192$, and a longer run at one of them gives $\lambda_{\mathrm{QD}}\approx0.1176$. So at $d=4$ the searches find, within their accuracy, no one-sided constant above $\Lambda(3)\approx0.1188$, consistent with $\Lambda(4)=\Lambda(3)$; the inequality $\Lambda(4)\ge\Lambda(3)$ is Lemma~\ref{lem:U}(d). At one point of $T_5$ the same method gives estimates between $0.1188$ and $0.1197$ ($\dagger$13).

\section{Open problems}\label{sec:openB}

\emph{The value of $\Lambda(3)$.} What is the exact value of $\Lambda(3)$, which lies in $[0.118,\frac15)$ by Theorems~\ref{thm:D3} and~\ref{thm:L3}, and is it attained at points of ranks $(5,5)$, where the searches of Section~\ref{ssec:d3} end? The proof of Theorem~\ref{thm:D3} gives no explicit upper bound below $\frac15$.

\emph{Rigid channels and the constants $\Lambda(d)$ for $d\ge4$.} Is there a rigid PPT channel $\M_d\to\M_3$ for some $d\ge4$? If not, then $\Lambda(d)<\frac15$ for every $d$, and $\lambda^*(d)<\frac15$ given \cite{Henry} (Lemma~\ref{lem:U}(d), (e) and Theorem~\ref{thm:D3}). By Corollary~\ref{cor:G3core} only the extreme points $\rho$ of $T_n$, $4\le n\le d$, at which both $\ker\rho$ and $\ker\rho^\Gamma$ meet every $\C^n\otimes V$ need to be examined, and at $n=4$ these include every extreme point with both ranks at most $7$ (Remark~\ref{rem:core}). For $d\ge4$, $\mathrm{QD}_d$ is larger than $\mathrm{SEP}_d$, and besides the equality at $d=3$ (Remark~\ref{rem:rigid}) the proof of Theorem~\ref{thm:D3} uses the classification of PPT entangled states of rank~$4$ on $\C^3\otimes\C^3$ and the size of the kernels at $d=3$. In view of the searches at $d=4$ in Section~\ref{ssec:d3} ($\dagger$13): is $\sup_d\Lambda(d)<\frac15$, or even $\Lambda(d)=\Lambda(3)$ for every $d\ge3$?

\emph{Pair-adapted certificates.} Is $\lambda_{\mathrm{PF}}(\Phi,\Psi)\le0$ for every PPT pair? Since $\lambda(\Phi,\Psi)\le\lambda_{\mathrm{PF}}(\Phi,\Psi)$ by \cite{Henry} (Section~\ref{ssec:beyondnum}), a positive answer would prove PPT$^2$ through a qutrit. At three residual points of \cite[$\dagger$1]{A}, where $\lambda(\Phi,\Psi)\ge0$, the searches of Section~\ref{ssec:beyondnum} ($\dagger$5) find $\lambda_{\mathrm{PF}}$ close to $0$; is $\lambda_{\mathrm{PF}}=0$ there?

\appendix
\section{The exact certificates}\label{app:certs}
The checkers of this appendix read only the deposited data files of their certificate and work in exact rational or Gaussian-rational arithmetic, so their checks do not depend on how the data were produced. The checkers also run on altered copies of certificate data, and every such control run fails as it must; [Supp, S1] lists them.

The data of Theorems~\ref{thm:CERT} and~\ref{thm:CERT1S} are Choi matrices $J(S)=\sum_{a,b}E_{ab}\otimes S(E_{ab})$, input factor first, with entries in $\mathbb Q(i)$ written as exact fractions. For Theorem~\ref{thm:CERT} they are $J(\Phi_Q)$ and $J(\Psi_Q)$ ($12\times12$) and $J(A_k)$, $J(B_k)$ ($6\times6$), $k=1,\dots,12$; for Theorem~\ref{thm:CERT1S} they are $J(\Phi_Q)$, the $J(A_k)$ and the isometries $\iota_k$ ($3\times2$), $k=1,\dots,16$. The factors are printed in [Supp, S1]; all data files are in the software deposit \cite{deposit}, and [Supp, S1] names their folders and the SHA256SUMS files that pin them. The factors $\Phi_Q$ (and $\Psi_Q$) are obtained from numerically extreme floating-point points, made strictly PPT by a shift of about $10^{-6}I$ and rounded to a dyadic grid, and the maps $A_k$, $B_k$ come from a semidefinite program, rounded and then corrected exactly; [Supp, S1] and the deposit give the details.

The checkers ($\dagger$1, $\dagger$2) verify:
\begin{enumerate}
\item the positive definiteness of $J(\Phi_Q)$ (and $J(\Psi_Q)$) and of the partial transposes;
\item for Theorem~\ref{thm:CERT1S}, $\iota_k^*\iota_k=I_2$;
\item the identity of maps, entrywise on Choi matrices: $\sum_kJ(B_k\circ A_k)=J(\mathrm{id})-\frac1{20}J(\tau)$, respectively $\sum_k(I\otimes\iota_k)J(A_k)(I\otimes\iota_k)^*=J(\mathrm{id})+\frac1{10}J(\tau)$, where $J(\mathrm{id})=|\Omega\rangle\langle\Omega|$ and $J(\tau)=I\otimes I$;
\item the positive definiteness of $J(A_k\circ\Phi_Q)=(\mathrm{id}\otimes A_k)(J(\Phi_Q))$ and of $J(\Psi_Q\circ B_k)$, and of their partial transposes;
\item for Theorem~\ref{thm:CERT1S}, the margins $J(A_k\circ\Phi_Q)-\frac1{6250}I\succ0$ and $J(A_k\circ\Phi_Q)^\Gamma-\frac1{6250}I\succ0$, the Hermiticity of every $J(A_k)$, and $(1791/10^8)^2\max_k\|J(A_k)\|_2^2\le(1/6250)^2$.
\end{enumerate}
Positive definiteness is decided by first testing exact Hermiticity and then applying Sylvester's criterion, with fraction-free Bareiss elimination, to the real symmetric matrix $\left(\begin{smallmatrix}\operatorname{Re}H&-\operatorname{Im}H\\\operatorname{Im}H&\operatorname{Re}H\end{smallmatrix}\right)$, which is positive definite if and only if $H$ is. The control runs alter the constant, one entry, the margin, the radius or a data file. The distance between the stored floating-point point $s_1$ and $J(\Phi_Q)$ is computed exactly by reading the binary64 entries as rationals.

\subsection{The certificates of Remark~\ref{rem:D3tiles}}\label{app:certsD3}
For each of the two points the data are the integer matrix $H$ (the identity for $\rho_T$), the constant $\frac1{10}$, the isometries $\iota_k$ ($3\times2$) and the matrices $X_k$ ($6\times6$, outer factor first), $k=1,\dots,18$, with entries in $\mathbb Q(i)$ written as exact fractions, in the format of the other certificates of this appendix. The checker ($\dagger$8) rebuilds $\rho_T$ from the five Tiles vectors and verifies:
\begin{enumerate}
\item $P^2=P$, $(P^\Gamma)^2=P^\Gamma$ and $\Tr P=5$, so that $\rho_T$ and $\rho_T^\Gamma$ are positive semidefinite;
\item $\det H\neq0$ and the positive definiteness of $\rho_A=\Tr_2\rho_H$;
\item $\iota_k^*\iota_k=I_2$ for every $k$;
\item the Hermiticity of every $X_k$ and the positive definiteness of $X_k$ and $X_k^\Gamma$, decided by Sylvester's criterion on the real matrix above, with exact rational elimination without pivoting;
\item the identity $\sum_k(I\otimes\iota_k)X_k(I\otimes\iota_k)^*=\rho_H+\frac1{10}\,\rho_A\otimes I$, entrywise, and $\frac1{10}<\frac15$.
\end{enumerate}
It also reports the exact ranks of $\rho_H$ and $\rho_H^\Gamma$, both equal to $4$; they follow from (a) and (b), because $\rho_H$ and $\rho_H^\Gamma$ are congruent, by the invertible $I\otimes H$, to $\rho_T=\frac14(I-P)$ and $\rho_T^\Gamma=\frac14(I-P^\Gamma)$, and $I-P$ and $I-P^\Gamma$ are idempotents of trace $4$. The data come from a semidefinite program at $\lambda=\frac1{10}$, rounded and then corrected exactly; the control runs alter the constant, one entry or a data file. The facts (a)--(e) and the ranks are also proved in Lean (Appendix~\ref{app:lean}).

\subsection{The certificates of Theorem~\ref{thm:L3} and Remark~\ref{rem:L3tiles}}\label{app:certsL3}
For Theorem~\ref{thm:L3} the data are $\rho_q$ ($9\times9$, entries in $2^{-40}\mathbb Z$), the constant $\frac{59}{500}$, and the matrices $Z$ ($9\times9$), $Q_0$, $Q_1$ ($18\times18$) and $Q_2$ ($27\times27$), all real and written as exact fractions; $Z$, $Q_1$ and $Q_2$ lie on the grid $2^{-30}$, and $Q_0$ is computed exactly from the identity of Lemma~\ref{lem:DL}. For Remark~\ref{rem:L3tiles} the data are the constant $\frac1{20}$ and matrices $Z$, $Q_0$, $Q_1$, $Q_2$ of the same shapes, and $\rho_T$ is rebuilt from the five Tiles vectors as in Appendix~\ref{app:certsD3}. All these files are in the software deposit \cite{deposit}, and [Supp, S1] names their folders and the SHA256SUMS files that pin them. Indices are ordered lexicographically, with the basis $e_a\otimes f_s$ of $\C^3\otimes\C^6$ in the order of the definition of $\Xi$. Two independent checkers ($\dagger$10, $\dagger$11) verify:
\begin{enumerate}
\item for Theorem~\ref{thm:L3}, the symmetry of $\rho_q$ and the positive definiteness of $\rho_q$, $\rho_q^\Gamma$ and $\Tr_2\rho_q$; for Remark~\ref{rem:L3tiles}, the facts (a) of Appendix~\ref{app:certsD3} and the positive definiteness of $\Tr_2\rho_T$;
\item the symmetry of $Z$, $Q_0$, $Q_1$, $Q_2$ and the identity of Lemma~\ref{lem:DL}, entrywise;
\item the positive definiteness of $Q_0$, $Q_1$ and $Q_2$;
\item with $R=\Tr_2\rho\otimes I$ and the stated constant $c_0$: $\Tr(ZR)>0$, $-\Tr(Z\rho)\ge c_0\Tr(ZR)$ and $c_0<\frac15$.
\end{enumerate}
The first checker decides positive definiteness by an $LDL^\top$ factorization without pivoting, cross-checked by an $LU$ factorization; the second, which does not form $\Xi$ as a matrix, uses Sylvester's criterion with fraction-free Bareiss elimination. As printed by the checkers, the decimal expansions of the exact ratios $-\Tr(Z\rho)/\Tr(ZR)$ begin $0.11820000$ and $0.05199999$. The control runs for Theorem~\ref{thm:L3} alter the constant, the data or the state, among them the constant $59100001/(5\cdot10^8)$ just above the ratio and a positive definite $\rho$ that is not PPT. Those for Remark~\ref{rem:L3tiles} alter a certificate of $\frac3{40}$ at $(I\otimes H')\rho_T(I\otimes H')^*$ for another matrix $H'$; the same checkers verify this certificate, which this paper does not use. The facts (a)--(d) are also proved in Lean, with corresponding Lean controls (Appendix~\ref{app:lean}); for Remark~\ref{rem:L3tiles} these include the constant $\frac{13}{250}$ just above the ratio. The data were found by the floating-point search of $\dagger$12.

\section{The Lean checks}\label{app:lean}
The exact facts $\dagger$1--$\dagger$3, $\dagger$8, $\dagger$10 and $\dagger$11 are proved in Lean~4 with Mathlib, on the deposited data. The data modules are generated from the deposited files and checked against them by an independent parser; the generators and the parser are in the folder \texttt{lean/gen} of the Lean archive. The integer copies used in kernel-only proofs are tied to the data modules by Lean theorems that evaluate compiled code, and decimal values are checked through rational brackets. For each theorem the deposit records whether the Lean kernel alone checks it or whether the proof also evaluates compiled code. Of the 507 theorems in the modules for the facts of this paper (statements, auxiliary and generated lemmas, and negative controls; the modules also check a third certificate that this paper does not use), the kernel alone checks 424, among them every fact of $\dagger$8, $\dagger$10 and $\dagger$11 and, for the integer copies of the data, every fact of $\dagger$1--$\dagger$3; the proofs of the other 83 also evaluate compiled code. The facts of Appendix~\ref{app:certsD3} are in target TC3 and the ranks there in targets TC3R and TC4; the facts of Appendix~\ref{app:certsL3} are in target TC4, with corresponding Lean controls. The Lean kernel alone checks every theorem of these three targets. Two kinds of steps are not formalized: the deductions in the text that derive results from the facts, such as the dual form of the level-$2$ test (Lemma~\ref{lem:DL}), which turns the facts of $\dagger$10 and $\dagger$11 into the bounds $\lambda_{\mathrm{QD}}(\rho_q)\ge\frac{59}{500}$ and $\lambda_{\mathrm{QD}}(\rho_T)\ge\frac1{20}$, and cited results, such as \cite{Henry}, the realignment criterion \cite{CW}, PPT$^2$ in dimension~$3$ \cite{CMHW,CYT} and the separability of PPT operators on $\C^3\otimes\C^2$ \cite{Woronowicz,HHH}, which turns the facts of $\dagger$8 into the separability of $\rho+\frac1{10}\,\rho_A\otimes I$ and underlies Remark~\ref{rem:rigid}. The Lean code is in the software deposit \cite{deposit}.

\section{Proof of Theorem~\ref{thm:D3}}\label{app:proofD3}
This appendix proves Theorem~\ref{thm:D3}, following the roadmap given after Corollary~\ref{cor:D3}; the proof is completed at its end, from Proposition~\ref{C:D1.1} and Theorem~\ref{C:DA}. We use the notation of Section~\ref{ssec:onesided} ($T_n$, $\lambda_{\mathrm{QD}}$, $\Lambda(d)$ and rigidity), together with Lemma~\ref{lem:U} and Remark~\ref{rem:rigid}. Here $U$ and $S'$ denote planes of the outer space and $V$ a plane of the middle space, introduced where they occur.

\subsection*{Notation}
$\rho$ acts on $\C^3\otimes\C^3$ (outer factor first, then middle). $\Gamma$ denotes the partial transpose on the outer factor; for product vectors $\langle x\otimes y|B^\Gamma|x\otimes y\rangle=\langle\bar x\otimes y|B|\bar x\otimes y\rangle$. $T_3=\{\rho\succeq0,\ \rho^\Gamma\succeq0,\ \Tr_2\rho=I\}$; $R=\rho_A\otimes I$ with $\rho_A=\Tr_2\rho$. $\lambda_{\mathrm{QD}}(\rho)=\min\{\lambda:\rho+\lambda R\text{ separable}\}$ (Remark~\ref{rem:rigid}). $K=\ker\rho$, $K'=\ker\rho^\Gamma$. A plane is a $2$-dimensional subspace $V$ of the middle space; $n$ denotes a normal vector, $V=n^\perp$. $S_V=\C^3\otimes V$, $K_V=K\cap S_V$, $K'_V=K'\cap S_V$ (the kernels of the compressions $\rho_V$, $\rho_V^\Gamma$). Vectors of $\C^3\otimes\C^3$ are identified with $3\times3$ matrices $k$ (rows outer, columns middle): $x\otimes y\leftrightarrow xy^\top$. Then $k\in S_{n^\perp}$ iff $k\bar n=0$, $\langle k|x\otimes y\rangle=\langle k\bar y|x\rangle$, and $(I\otimes\langle y|)k=k\bar y$. For an operator $Z$: $z(x,y)=\langle x\otimes y|Z|x\otimes y\rangle$, $Z_x=(\langle x|\otimes I)Z(|x\rangle\otimes I)$ (middle $3\times3$), $Z^y=(I\otimes\langle y|)Z(I\otimes|y\rangle)$ (outer $3\times3$). $\pi_y\colon K\to\C^3$, $k\mapsto k\bar y$. ``Generic'' means outside a proper real-algebraic subset. $A(c)$ is the antisymmetric tensor whose matrix is the cross-product matrix $[c]_\times$; $A_3=\{A(c)\}$ is the antisymmetric subspace.

\subsection*{Reduction to extreme rays of the PPT cone}
\begin{proposition}\label{C:D1.1}
$\Lambda(3)=\max\lambda_{\mathrm{QD}}$ over extreme rays $\rho$ of the PPT cone of $\C^3\otimes\C^3$. If no extreme ray with $\rho_A\succ0$ is rigid, then $\Lambda(3)<\frac15$.
\end{proposition}

\begin{proof}
A maximizer $\rho^*\in T_3$ exists (Lemma~\ref{lem:U}(b), compactness). It is a finite sum of extreme rays $\rho_k$. If every $\rho_k+\lambda R_k$ is separable, then so is $\rho^*+\lambda R^*$, by linearity of $R$ in $\rho$. Therefore $\lambda_{\mathrm{QD}}(\rho^*)\le\max_k\lambda_{\mathrm{QD}}(\rho_k)$, and each $\lambda_{\mathrm{QD}}(\rho_k)\le\Lambda(3)$, since Lemma~\ref{lem:U}(a) shows that values of PPT operators with singular marginal are values on some $T_n$, $n\le2$. Rays with singular $\rho_A$ live on a $2\times3$ system and are separable (value $\le0$); separable rays have value $\le0$. Rigidity is invariant under outer congruences (Lemma~\ref{lem:U}(a)).
\end{proof}

\begin{proposition}\label{C:D1.2}
Let $\rho$ be a PPT entangled extreme ray with $\rho_A\succ0$, $r=\rank\rho$, $s=\rank\rho^\Gamma$. Then
\[
(r,s)\in\{(4,4),(5,5),(5,6),(6,5),(5,7),(7,5),(6,6)\}.
\]
\end{proposition}

\begin{proof}
We have $r,s\ge4$ because a PPT operator of rank $\le3$ whose outer marginal has rank $3$ is separable \cite{HLVC} and $\Tr_2\rho^\Gamma=\rho_A^\top$. The real span of the face of $\rho$ is $\{X=X^*:\operatorname{ran}X\text{ in }\operatorname{ran}\rho,\ \operatorname{ran}X^\Gamma\text{ in }\operatorname{ran}\rho^\Gamma\}$, of dimension $\ge r^2+s^2-81$; extremality makes it $1$, so $r^2+s^2\le82$. By \cite[Corollary~28]{CD}, $r=4$ forces $s=4$, and symmetrically $s=4$ forces $r=4$. This follows from \cite[Theorem~25]{CD}, by which every rank-$4$ PPT entangled two-qutrit state is $(A\otimes B)\Pi_\psi(A\otimes B)^*$ with $\Pi_\psi$ proportional to the projection onto the orthocomplement of an orthogonal UPB $\psi$, so $\rho^\Gamma$ is the analogous state for the UPB $\{\bar\varphi_k\otimes\chi_k\}$.
\end{proof}

\begin{fact}[Remark~\ref{rem:rigid}]\label{C:D1.3}
If $\rho\in T_3$ (or a PPT $\rho$ with $\rho_A\succ0$) is rigid, then $K$ and $K'$ meet $S_V$ for every plane $V$. This is Theorem~\ref{thm:G3} with $n=3$, applied with Remark~\ref{rem:G3filter} when $\rho_A\neq I$; its proof uses only linear algebra.
\end{fact}

\begin{fact}\label{C:D1.4}
Rigidity of $\rho$ and of $\rho^\Gamma$ are equivalent (Lemma~\ref{lem:U}(f)(ii) is symmetric under $\rho\leftrightarrow\rho^\Gamma$, $Z\leftrightarrow Z^\Gamma$), and $\rho^\Gamma$ is again a PPT extreme ray with outer marginal $\rho_A^\top\succ0$ and kernels $(K',K)$.
\end{fact}

\subsection*{The dual witness: zeros and slices}
\begin{lemma}[zeros]\label{C:D2.1}
Let $\rho$ (PPT, $\rho_A\succ0$) be rigid. After an outer congruence assume $\rho\in T_3$. There is $Z\neq0$ with
\begin{enumerate}
\item[(a)] $Z$ block-positive;
\item[(b)] $\Tr(Z\rho)=-\Tr(Z)/5<0$;
\item[(c)] for every plane $V$: $Z_V=a_V+b_V^\Gamma$ with $a_V\succeq0$ supported on $K_V$ and $b_V\succeq0$ supported on $K'_V$ ($Z_V$ the compression of $Z$ to $S_V$);
\item[(d)] $z(x,y)=0$ whenever, for some plane $V$ containing $y$, $x\otimes y$ is orthogonal to $K_V$ and $\bar x\otimes y$ is orthogonal to $K'_V$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (c) is the implication (i)~$\Longrightarrow$~(ii) of Lemma~\ref{lem:U}(f). For (a), given $x$ and $y$, pick $V$ containing $y$. Then $z(x,y)=\langle xy|a_V|xy\rangle+\langle\bar xy|b_V|\bar xy\rangle\ge0$. In the situation of (d), both terms vanish. For (b), $\Tr(Z_V\rho_V)=\Tr(a_V\rho_V)+\Tr(b_V\rho_V^\Gamma)=0$ for every $V$. Summing over the twelve planes of \eqref{eq:MUB} ($\sum_k\Ad_{\Pi_k}=5\,\mathrm{id}+\tau$) gives $5\Tr(Z\rho)+\Tr Z=0$, and $\Tr Z>0$ as $Z\neq0$ is block-positive and $I\otimes I$ is interior to $\mathrm{SEP}$. The witness transforms covariantly under outer congruences, so (a), (c), (d) hold for any PPT $\rho$ with $\rho_A\succ0$ in its own coordinates, and (b) reads $\Tr(Z\rho)=-\Tr(Z(\rho_A\otimes I))/5<0$. Later arguments use (b) only through the inequality $\Tr(Z\rho)<0$.
\end{proof}

\begin{lemma}[slices]\label{C:D2.2}
For $Z$ as in Lemma~\ref{C:D2.1}: $Z_x\neq0$ for all $x\neq0$ and $Z^y\neq0$ for all $y\neq0$.
\end{lemma}

\begin{proof}
If $Z_x=0$, then $z(x,y)=0$ for all $y$. Since $Z^y\succeq0$ by (a), this gives $Z^yx=0$, that is, $(I\otimes\langle y|)Z(x\otimes y)=0$ for all $y$. The expression $(I\otimes\langle y'|)Z(x\otimes y)$ is sesquilinear in $(y',y)$ and vanishes on the diagonal, so by polarization $Z(x\otimes y)=0$ for all $y$. So $Z$ lives on $x^\perp\otimes\C^3$, a $2\times3$ system, where block-positive operators are decomposable \cite{Woronowicz}. Transporting the decomposition with an isometry $\iota$ onto $x^\perp$, using $(\iota\otimes I)Q^\Gamma(\iota\otimes I)^*=((\bar\iota\otimes I)Q(\bar\iota\otimes I)^*)^\Gamma$ with $\Gamma$ on the $\C^2$ factor in $Q^\Gamma$, gives $Z=Q_1+Q_2^\Gamma$ with $Q_i\succeq0$, and then $\Tr(Z\rho)\ge0$, contradicting (b). $Z^y=0$ is the same with the factors exchanged ($3\times2$ system).
\end{proof}

\begin{lemma}[slice of rank $\le1$]\label{C:D2.3}
A PPT $\sigma$ on $\C^3\otimes\C^3$ with an outer slice $\sigma_p=(\langle p|\otimes I)\sigma(|p\rangle\otimes I)$ of rank $\le1$ ($p\neq0$) is separable; likewise for a middle slice.
\end{lemma}

\begin{proof}
Apply an outer unitary $O$ with $Op=\|p\|e_1$, and note that the partial transpose of $(O\otimes I)\sigma(O\otimes I)^*$ is $(\bar O\otimes I)\sigma^\Gamma(\bar O\otimes I)^*$. Denote the blocks of $\sigma$ by $s_{kl}$. If $s_{11}=0$, the state lives on the $2\times3$ system $\spn(e_2,e_3)\otimes\C^3$ and is separable. Otherwise $s_{11}=c\,tt^*$ with $c>0$. Positivity gives $s_{1l}=tv_l^*$; positivity of $\sigma^\Gamma$, whose $(1,l)$ block is $s_{l1}=v_lt^*$, gives $v_l=\gamma_lt$. With $v=e_1\otimes t$ and $g=ce_1+\gamma_2e_2+\gamma_3e_3$: $\sigma v=\|t\|^2g\otimes t$, $\sigma^\Gamma v=\|t\|^2\bar g\otimes t$, $\langle v|\sigma|v\rangle=\langle v|\sigma^\Gamma|v\rangle=c\|t\|^4$. The Schur complements $\sigma''=\sigma-(1/c)|gt\rangle\langle gt|$ and $\sigma''^\Gamma=\sigma^\Gamma-(1/c)|\bar gt\rangle\langle\bar gt|$ are positive semidefinite, and $\sigma''(e_1\otimes y)=0$, so $\sigma''$ is PPT on $\spn(e_2,e_3)\otimes\C^3$, hence separable. The case of a middle slice follows by exchanging the factors.
\end{proof}

\begin{corollary}\label{C:D2.4}
If $\rho$ is PPT entangled with $\rho_A\succ0$, neither $K$ nor $K'$ contains a subspace $u\otimes S$ or $S'\otimes q$ ($S$, $S'$ planes).
\end{corollary}

\begin{proof}
If $u\otimes S$ lies in $K$, then $\rho_u$ kills $S$ and so has rank $\le1$, and if $u\otimes S$ lies in $K'$, then $(\rho^\Gamma)_u$ has rank $\le1$, so $\rho^\Gamma$, and hence $\rho$, is separable. The case $S'\otimes q$ is the same with middle slices. Also $u\otimes\C^3$ is not in $K$ or $K'$, as it would make $\rho_A$ singular.
\end{proof}

\begin{lemma}[middle slices of rank $\le1$]\label{C:D2.5}
If $Z$ is block-positive and $\rank Z^y\le1$ for every $y$, then $Z=c|w\rangle\langle w|$, $Z=c(|w\rangle\langle w|)^\Gamma$ or $Z=|c_0\rangle\langle c_0|\otimes Y$ with $c\ge0$, $Y\succeq0$; in every case $Z$ is decomposable, so under Lemma~\ref{C:D2.1} this is impossible.
\end{lemma}

\begin{proof}
$M(a,b):=(I\otimes\langle a|)Z(I\otimes|b\rangle)$ is antilinear in $a$, linear in $b$, $M(a,b)^*=M(b,a)$, $M(y,y)=Z^y$. The $2\times2$ minors of $M$ are polynomials in $(\bar a,b)$ vanishing on $\{a=b\}$, a maximal totally real set, hence everywhere, so $\rank M(a,b)\le1$ for all $a$, $b$. A bilinear map $N$ with values of rank $\le1$ has one of the forms $c(\alpha)r(b)^\top$, $c(b)r(\alpha)^\top$, $c_0r(\alpha,b)^\top$, $c(\alpha,b)r_0^\top$, where $\alpha=\bar a$. For fixed $\alpha$, the values form a linear space of rank-one matrices, so they share a column or a row. If the values share a column for generic $\alpha$ and a row for generic $b$, then $N=c(\alpha)r(b)^\top$ after rescaling, since bilinearity makes the scalar constant. If both share columns, the column is constant. The other cases are the transposes. Hermiticity then gives $M(a,b)=\lambda C\bar ab^\top C^*$ (so $Z=\lambda|w\rangle\langle w|$, $w=\sum_sCe_s\otimes e_s$), $M(a,b)=\mu Cba^*C^*$ (so $Z=\mu(|w'\rangle\langle w'|)^\Gamma$, $w'=\sum_t\bar Ce_t\otimes e_t$), or $M(a,b)=m(a,b)c_0c_0^*$ (so $Z=|c_0\rangle\langle c_0|\otimes Y$); positivity of $M(y,y)$ fixes the signs.
\end{proof}

\begin{lemma}[product surfaces]\label{C:D2.6}
Let $L$ be a subspace of $\C^3\otimes\C^3$ with $\dim L\le4$ that contains $u\otimes c$ for $u$ in a nonempty open subset of $\mathbb{P}^2$ (outer), or for $c$ in a nonempty open subset of $\mathbb{P}^2$ (middle). Then $L$ contains $u_0\otimes S$ or $S'\otimes c_0$ for some planes $S$, $S'$.
\end{lemma}

\begin{proof}
Suppose not. Then for each $u$ the set $\{c:u\otimes c\in L\}$ and for each $c$ the set $\{u:u\otimes c\in L\}$ are at most lines, so $\mathcal{S}=\mathbb{P}(L)\cap\mathrm{Segre}$ has a $2$-dimensional irreducible component $\mathcal{S}_0$ dominating both factors. If $\dim L\le3$, $\mathcal{S}_0=\mathbb{P}(L)$ would be a linear space of rank-one matrices ($u_0\otimes\C^3$ or $\C^3\otimes c_0$), contrary to our assumption. Let $\dim L=4$. Rank-one matrices are singular points of $\{\det=0\}$ ($\operatorname{adj}=0$). If $\det$ is not identically $0$ on $L$, $D_L=\mathbb{P}(L)\cap\{\det=0\}$ is a cubic surface whose singular locus contains $\mathcal{S}_0$; a reduced cubic surface has singular locus of dimension $\le1$, so $\det|_L=l^2l'$ or $l^3$ and $\mathcal{S}_0$ is the plane $\{l=0\}$, a $\mathbb{P}^2$ of rank-one matrices, which is excluded. If $\det=0$ on $L$, $L$ is a space of singular matrices of dimension $4$, hence a compression space, as $\mathrm{Skew}_3$ has dimension $3$. A common kernel vector $v_0$ forces $c^\top v_0=0$, a common cokernel vector forces $u$ into a plane, and the $(2,1)$-type (a plane $A$ mapped into a line $B$) forces $c$ onto a line or $u$ into $B$ ($\mathcal{S}_0$ is irreducible); each contradicts dominance.
\end{proof}

\begin{lemma}[kernels that meet every $S_V$]\label{C:D2.7}
Let $L$ be a subspace with $L\cap S_V\neq0$ for every plane $V$, containing no $u\otimes S$, $S'\otimes q$, $u\otimes\C^3$.
\begin{enumerate}
\item[(a)] $\dim L=2$ is impossible.
\item[(b)] If $\dim L=3$, then $L$ is contained in $U\otimes\C^3$ for an outer plane $U$ (``type U''), or $L=(G\otimes H)A_3$ with $G$, $H$ invertible (``type T''); in both cases $\dim L_V=1$ for generic $V$.
\item[(c)] If $\dim L=4$ and $\dim L_V\ge2$ for every $V$, then $L$ is in $U\otimes\C^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
With a basis $k_m$ of $L$, $L$ meets $S_{n^\perp}$ iff the matrix $N(l)=[k_1l\,|\,\dots]$ ($l=\bar n$) is singular. (a) The $3\times2$ matrices $N(l)$ all have rank $\le1$, so they share a column space, since a common row space would give a linear relation among the $k_m$. Then $L=u\otimes S$, which the hypothesis rules out. (b) $\{N(l)\}$ is a linear space of singular $3\times3$ matrices, so by \cite{Atkinson,EH} it lies in a compression space or is equivalent to $\mathrm{Skew}_3$. A common kernel vector gives a linear relation among the $k_m$. A common cokernel vector $u$ gives $u^\top k_m=0$, i.e.\ $L$ in $U\otimes\C^3$. The $(2,1)$-type gives $u\otimes S$ in $L$ for an outer vector $u$ and a middle plane $S$, contrary to the hypothesis. Skew-type gives $N(l)=X[L_0l]_\times Y$, i.e.\ $L=(X\otimes L_0^\top)A_3$. If $\dim L_V\ge2$ for every $V$, the maps $k\mapsto kl$ have rank $\le1$, which forces $L$ into $u\otimes\C^3$ or a common $2$-dimensional kernel, and both are excluded.

(c) The $3\times4$ maps $k\mapsto kl$ have rank $\le2$ for all $l$. By \cite{Atkinson}, spaces of bounded rank $2$ lie in compression spaces or are of $\mathrm{Skew}_3$-type. Skew-type and the types $(2,0)$, $(3,1)$ are excluded, because a common kernel vector of all $k\mapsto kl$ is $0$ and a $3$-dimensional subspace mapped into a line is $u\otimes\C^3$. This leaves $L$ in $U\otimes\C^3$.
\end{proof}

\begin{proposition}[rank $4$]\label{C:D2.8}
No PPT entangled $\rho\in T_3$ with $\rank\rho=4$ is rigid.
\end{proposition}

\begin{proof}
By \cite[Theorem~25]{CD} $\rho$ is proportional to $(A\otimes B)\Pi(A\otimes B)^*$ with $A$, $B$ invertible and $\Pi$ the projection onto the orthocomplement of an orthogonal UPB $\{\varphi_k\otimes\chi_k\}$, $k=1,\dots,5$. So $K=\spn\{a_k\otimes b_k\}$ with $a_k=A^{-*}\varphi_k$, $b_k=B^{-*}\chi_k$. Any three $a_k$ are linearly independent: if $\varphi_1$, $\varphi_2$, $\varphi_3$ spanned at most a plane, a vector $x$ orthogonal to them and $y$ orthogonal to $\chi_4$, $\chi_5$ would give a product vector $x\otimes y$ orthogonal to the UPB. The same holds for the $b_k$. Hence the $a_k\otimes b_k$, and the $\bar a_k\otimes b_k$, are linearly independent, as contracting with a vector orthogonal to two of the $b$'s shows. Each $\bar a_k\otimes b_k$ lies in $K'$, as $\langle\bar ab|\rho^\Gamma|\bar ab\rangle=\langle ab|\rho|ab\rangle=0$. By \cite{HLVC}, a PPT operator of rank $\le3$ with rank-$3$ marginal is separable, so $\rank\rho^\Gamma\ge4$. Hence $K'=\spn\{\bar a_k\otimes b_k\}$.
\begin{enumerate}
\item[(1)] For $i\neq j$ let $V_{ij}=\spn(b_i,b_j)$. Then $K_{V_{ij}}=\spn(a_ib_i,a_jb_j)$. If $\sum_kc_ka_k\otimes b_k$ lies in $S_{V_{ij}}$, contracting with $n$ orthogonal to $V_{ij}$ gives $\sum_{k\notin\{i,j\}}c_k\langle n|b_k\rangle a_k=0$ with $\langle n|b_k\rangle\neq0$, so those $c_k$ vanish. Likewise $K'_{V_{ij}}=\spn(\bar a_ib_i,\bar a_jb_j)$.
\item[(2)] Fix $i\neq l$ and $x\neq0$ orthogonal to $a_i$ and $a_l$. For $y\in V_{il}$, $x\otimes y$ is orthogonal to $K_{V_{il}}$ and $\bar x\otimes y$ to $K'_{V_{il}}$, so $z(x,y)=0$ (Lemma~\ref{C:D2.1}(d)).
\item[(3)] The three $b_j$ with $j\notin\{i,l\}$ span $\C^3$, so $\langle b_j|b_i\rangle\neq0$ for one of them. Put $w=b_i-(\langle b_j|b_i\rangle/\langle b_j|b_j\rangle)b_j\in V_{ij}$, orthogonal to $b_j$. Then $x\otimes w$ is orthogonal to $K_{V_{ij}}$ (as $\langle a_i|x\rangle=0$ and $\langle b_j|w\rangle=0$) and $\bar x\otimes w$ to $K'_{V_{ij}}$, so $z(x,w)=0$. And $w$ is not in $V_{il}$ (otherwise $b_j$ would lie in $\spn(b_i,b_l)$).
\item[(4)] The positive semidefinite matrix $Z_x$ vanishes, as a quadratic form, on $V_{il}$ and at $w$, hence on $V_{il}+\C w=\C^3$, so $Z_x=0$, contradicting Lemma~\ref{C:D2.2}.\qedhere
\end{enumerate}
\end{proof}

\subsection*{Four lemmas on rigid rays}
In this subsection $\rho$ is PPT and rigid with $\rho_A\succ0$, and $Z$ is as in Lemma~\ref{C:D2.1}.

\begin{lemma}[type U]\label{C:D3.1}
There is no $x_0\neq0$ such that $x_0\otimes y$ is orthogonal to $K_V$ for every $y\in V$, for generic $V$, and such that $M'_V:=(\langle\bar x_0|\otimes I)K'_V$ (a subspace of $V$) has dimension $\le1$ for generic $V$.
\end{lemma}

\begin{proof}
Suppose that such an $x_0$ exists. For generic $V$ let $Y_V=\{y\in V:\langle m|y\rangle=0\text{ for }m\in M'_V\}$. Then $Y_V\neq0$. For $y\in Y_V$, $x_0\otimes y$ is orthogonal to $K_V$ and $\bar x_0\otimes y$ to $K'_V$ ($\langle k'|\bar x_0\otimes y\rangle=\langle(\langle\bar x_0|\otimes I)k'|y\rangle$), so $z(x_0,y)=0$ by Lemma~\ref{C:D2.1}(d), and $Z_{x_0}y=0$. By Lemma~\ref{C:D2.2}, $Z_{x_0}\neq0$, so all $Y_V$ lie in a plane $g^\perp$. If $M'_V=0$ for generic $V$, then $Y_V=V$, which is impossible. Hence $M'_V=\C m'_V$ for generic $V$, and $Y_V=V\cap g^\perp$, i.e.\ $m'_V$ is parallel to $\Pi_Vg$ (the vectors of $V$ orthogonal to $V\cap g^\perp$). $K'_V$, hence $M'_V$, depends algebraically on $\nu=\bar n$; take a polynomial generator $m'(\nu)$. Then
\[
p(\nu,n):=m'(\nu)\wedge\bigl((\nu^\top n)g-(\nu^\top g)n\bigr)
\]
vanishes for $\nu=\bar n$, $n$ in an open set, hence identically. For $\nu^\top g\neq0$ the matrix $g\nu^\top-(\nu^\top g)I$ has rank $2$, so $m'(\nu)$ is parallel to every vector of a plane. Therefore $m'(\nu)=0$ for generic $\nu$, a contradiction.
\end{proof}

\begin{lemma}[rank-$2$ middle slices]\label{C:D3.2}
Suppose $\dim K_V=\dim K'_V=1$ for generic $V$, $K_V=\C k_V$, $K'_V=\C k'_V$. For $y\in V$ put $u_V(y)=k_V\bar y$ and $u'_V(y)=\operatorname{conj}(k'_V\bar y)$. Then on an open dense set of $y$, $\rank Z^y=2$ and, for generic $V$ containing $y$, $u_V(y)$ and $u'_V(y)$ are linearly independent and span $\Pi(y):=\operatorname{ran}Z^y$.
\end{lemma}

\begin{proof}
For $y\in V$, $Z^y=(I\otimes\langle y|)Z_V(I\otimes|y\rangle)=s_Vu_Vu_V^*+t_Vu'_V{u'_V}^*$ with $s_V,t_V\ge0$ by Lemma~\ref{C:D2.1}(c). Here the $\Gamma$-part contributes the transpose of an outer block, and $(vv^*)^\top=\bar v\bar v^*$. So $\rank Z^y\le2$ for all $y$. By Lemma~\ref{C:D2.5}, $\rank Z^y\le1$ cannot hold for all $y$; that condition is algebraic, so $\rank Z^y=2$ on an open dense set, and there the formula forces $s_V,t_V>0$ and the stated spans.
\end{proof}

\begin{lemma}[type T]\label{C:D3.3}
It cannot be that, after an outer congruence, $K_V=\C A(\bar n)$ for generic $V=n^\perp$, $\dim K'_V=1$ for generic $V$, and $\dim K'\le4$.
\end{lemma}

\begin{proof}
Suppose that these three conditions hold after an outer congruence. Here $u_V(y)=A(\bar n)\bar y=\pm\operatorname{conj}(n\times y)$. As $V$ runs through the planes containing $y$, $n$ runs through $y^\perp$ and $\operatorname{conj}(n\times y)$ through the whole outer plane $y^\perp$. By Lemma~\ref{C:D3.2}, $\Pi(y)=y^\perp$ for generic $y$, hence $u'_V(y)$ lies in $y^\perp$, that is, $y^\top k'_V\bar y=0$. For generic $V$ this holds on an open subset of $V$, hence for all $y\in V$. Put $C=\operatorname{conj}(k'_V)$. Then $Cn=0$ because $k'_V$ lies in $S_V$, and $y^*Cy=0$ on $V$, so $\Pi_VC\Pi_V=0$ and $C=nc^*$ with $c\in V$, i.e.\ $k'_V=\bar n\otimes c$. Thus $K'$ contains product vectors whose outer factors $\bar n$ fill an open set, and Lemma~\ref{C:D2.6} gives $u_0\otimes S$ or $S'\otimes c_0$ inside $K'$, contradicting Corollary~\ref{C:D2.4}.
\end{proof}

\begin{lemma}[$4$-dimensional kernels of generic dimension $1$]\label{C:D3.4}
Suppose $\dim K=4$ and $\dim K_V=\dim K'_V=1$ for generic $V$. Let $k(v)$ be a polynomial generator of $K_V$ as a function of $v=\bar n$ (so $k(v)v=0$), and $K_0=\spn\{k(v)\}$. Then $\dim K_0=3$, $K_V=K_0\cap S_V$ for generic $V$, and $K_0$ meets every $S_V$.
\end{lemma}

\begin{proof}
For $y$ let $E_y=\{v:v^\top y=0\}$ (the planes through $y$) and $S_y=\spn k(E_y)$, of constant dimension for generic $y$. By Lemma~\ref{C:D3.2}, $\pi_y(S_y)$ lies in the plane $\Pi(y)$. The kernel of $\pi_y$ on $K$ is $K_{y^\perp}=\C k(\bar y)$ ($y^\perp$ is a generic plane). Hence $\dim S_y-[k(\bar y)\in S_y]\le2$.
\begin{itemize}
\item $\dim S_y=4$ is impossible. $\dim S_y=1$: then $k(E_y)$ is a single vector killing the plane $E_y$, i.e.\ $a(y)\otimes y\in K$ for generic $y$; Lemma~\ref{C:D2.6} (middle factors fill an open set) and Corollary~\ref{C:D2.4} exclude this.
\item $\dim S_y=3$: then $k(\bar y)$ is in $S_y$ for generic $y$. With $E_y=\spn(y\times e_1,y\times e_2)$ the coefficients $c_j(y)$ of $k$ on $E_y$ are polynomial in $y$; $F(y,w)=\det[c_{j1}(y),c_{j2}(y),c_{j3}(y),k(w)]$ vanishes for $w=\bar y$, $y$ in an open set, hence identically, so $k(w)$ is in $S_y$ for every $w$. Hence $K_0=S_y$, so $\dim K_0=3$.
\item $\dim S_y=2$: the image of every line of $\mathbb{P}^2$ under $k$ lies in a line of $\mathbb{P}(K)$, so the closure of the image contains the line through any two general points of it; it is linear of dimension $\le2$, and $\dim K_0\le3$.
\end{itemize}
In the last two cases $K_0$ contains $K_V$ for generic $V$, and meeting $S_V$ is a closed condition, so $K_0$ meets every $S_V$. By Lemma~\ref{C:D2.7}(a), $K_0$ cannot be $2$-dimensional, so $\dim K_0=3$.
\end{proof}

\subsection*{No rigid extreme ray}
\begin{theorem}\label{C:DA}
No PPT entangled extreme ray $\rho$ with $\rho_A\succ0$ is rigid.
\end{theorem}

\begin{proof}
Suppose that $\rho$ is a rigid PPT entangled extreme ray with $\rho_A\succ0$, and let $r$, $s$ be as in Proposition~\ref{C:D1.2}. By Fact~\ref{C:D1.3}, $K$ and $K'$ meet every $S_V$. By Fact~\ref{C:D1.4} we may swap $\rho$ and $\rho^\Gamma$. The case $(r,s)=(4,4)$ is excluded by Proposition~\ref{C:D2.8}. By Lemma~\ref{C:D2.7}(a), a $2$-dimensional kernel cannot meet every $S_V$, so the cases $(r,s)=(5,7)$ and $(7,5)$ are excluded. Otherwise both kernels have dimension $3$ or $4$ ($(r,s)$ among $(5,5)$, $(5,6)$, $(6,5)$, $(6,6)$). By Lemma~\ref{C:D2.7}, a $3$-dimensional kernel is of type U or type T and has generic dimension $1$; a $4$-dimensional kernel has generic dimension $1$ unless it lies in some $U\otimes\C^3$.
\par\noindent(i) One kernel is contained in $U\otimes\C^3$ for an outer plane $U$. Swapping $\rho$ and $\rho^\Gamma$ if necessary, we may assume that this kernel is $K$. Take $x_0$ orthogonal to $U$.
\begin{itemize}
\item If $\dim K'_V=1$ generically, Lemma~\ref{C:D3.1} applies ($M'_V$ has dimension $\le1$).
\item Otherwise $K'$ is $4$-dimensional and lies in $U'\otimes\C^3$ (Lemma~\ref{C:D2.7}(c)). If $\dim K=3$, then $\dim K_V=1$ generically and Lemma~\ref{C:D3.1} applies to $\rho^\Gamma$. If $\dim K=4$, then both kernels are $4$-dimensional and of type U, and for every $a\in U$ the two linear conditions that $a\otimes b$ be orthogonal to the $2$-dimensional orthocomplement of $K$ in $U\otimes\C^3$ have a solution $b\neq0$, so $a\otimes b$ is in $K$ and $\bar a\otimes b$ in $K'$ (as $\langle\bar ab|\rho^\Gamma|\bar ab\rangle=\langle ab|\rho|ab\rangle=0$), whence $\bar a$ is in $U'$ for all $a\in U$. Thus $U'=\bar U$, so $\bar x_0$ is orthogonal to $U'$. Then $x_0\otimes y$ lies in $\operatorname{ran}\rho$ and $\bar x_0\otimes y$ in $\operatorname{ran}\rho^\Gamma$, so $\rho-\varepsilon|x_0y\rangle\langle x_0y|$ is PPT for small $\varepsilon>0$ and $\rho$ is not extreme, a contradiction.
\end{itemize}
\noindent(ii) No kernel lies in any $U\otimes\C^3$. Then $\dim K_V=\dim K'_V=1$ generically.
\begin{itemize}
\item If $K$ is $3$-dimensional, it is of type T, $K=(G\otimes H)A_3$. Write it with an outer map:
\[
(G\otimes H)A_3=(GH^{-1}\otimes I)(H\otimes H)A_3=(GH^{-1}\otimes I)A_3,
\]
since $(M\otimes M)A_3=A_3$. The outer congruence by $F=(GH^{-1})^*$ gives the kernel $(F^{-*}\otimes I)K=A_3$, so $K_V=\C A(\bar n)$, and Lemma~\ref{C:D3.3} applies ($\dim K'\le4$). If $K'$ is $3$-dimensional, the same argument applies to $\rho^\Gamma$.
\item If both are $4$-dimensional ($(r,s)=(5,5)$), Lemma~\ref{C:D3.4} gives a $3$-dimensional $K_0$ inside $K$ with $K_V=K_0\cap S_V$ generically, meeting every $S_V$ and containing no $u\otimes S$ (Corollary~\ref{C:D2.4}). By Lemma~\ref{C:D2.7}(b), $K_0$ is of type U or of type T. If $K_0$ is of type U, Lemma~\ref{C:D3.1} applies with $x_0$ orthogonal to $U$, since $K_V$ is in $K_0$. If $K_0$ is of type T, then $K_0=(G\otimes H)A_3=(GH^{-1}\otimes I)A_3$, and Lemma~\ref{C:D3.3} applies after the outer congruence by $F=(GH^{-1})^*$, which makes $K_0=A_3$ and $K_V=\C A(\bar n)$ for generic $V$, with $\dim K'=4$.
\end{itemize}
Each case leads to a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D3}]
By Proposition~\ref{C:D1.1} and Theorem~\ref{C:DA}, $\Lambda(3)<\frac15$, so $\lambda_{\mathrm{QD}}(\rho)\le\Lambda(3)<\frac15$ for every $\rho\in T_3$, and no $\rho\in T_n$, $n\le3$, is rigid (for $n\le2$, every element of $T_n$ is separable).
\end{proof}

\end{document}